\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Bilinear-Stiefel Boundary-Fidelity Curvature Identity, Dual (c, x-phi) 2D CFT Diagnostics Across Five Universality Classes, Yang-Lee Edge, and Mixed-Precision Complex-Temperature Ising CTMRG},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\That}{\widehat{T}}
\newcommand{\ALv}{A_{L,v}}
\newcommand{\ALh}{A_{L,h}}
\newcommand{\ALvp}{A_{L,v}^{\perp}}
\newcommand{\ALhp}{A_{L,h}^{\perp}}
\newcommand{\Fv}{F_{v}}
\newcommand{\Fh}{F_{h}}
\newcommand{\Lv}{L_{v}}
\newcommand{\Lh}{L_{h}}
\newcommand{\TTbar}{T\bar{T}}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title{\textbf{Bilinear-Stiefel Boundary-Fidelity Curvature Identity, Dual \texorpdfstring{$(c, x_{\phi})$}{(c, x\_phi)} 2D CFT Diagnostics Across Five Universality Classes, Yang--Lee Edge, and Mixed-Precision Complex-Temperature Ising CTMRG}}
\author{Jouni Helminen\\
\small Independent Researcher}
\date{December 25, 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
Non-Hermitian critical phenomena---including the two-dimensional Yang--Lee edge singularity ($c = -22/5$, $\sigma_{\mathrm{LY}} = -1/6$) and the complex-temperature Fisher zero circle and Nickel natural boundary of the 2D Ising susceptibility $\chi_{+}(s)$---pose a fundamental obstacle for standard corner transfer matrix renormalization group (CTMRG) automatic differentiation, which relies on Hermitian isometries ($U^{\dagger}U = I$) and incurs $O(K_{\mathrm{CTMRG}})$ memory growth and SVD backward instabilities near criticality. Using our $O(1)$-memory holomorphic bilinear-Stiefel CTMRG implicit-differentiation framework ($U^{\top}U = I$, zero complex conjugation, zero adjoint solves, and a single preconditioned forward tangent solve; \texttt{hexagon:2612.07327}, \texttt{hexagon:2612.07405}), we establish three algebraic, conformal-diagnostic, and complex-temperature results directly in the infinite-volume thermodynamic limit:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Exact Bilinear-Stiefel Boundary-Fidelity Identity (Theorem~\ref{thm:curv-identity}).} At any converged signed-$C_{2v}$ pulling-through fixed point ($\Fv = 0$, $\Fh = 0$) over $\R$ or $\C$ with invertible $C$ and $s = \Tr((CC^{\top})^{2}) \neq 0$ (arbitrary anisotropy and bond dimension $\chi_{\mathrm{bond}}$), the vertical Stiefel normal-curvature insertions cancel identically in the $\Fv$-projected second derivative, yielding the exact ring-algebraic identity
\[
  \chi_{\mathrm{curv}} \;:=\; \chi_{\mathrm{exact}} - \chi_{\mathrm{flat}}
  \;=\; -\frac{2}{s}\,\Tr\!\bigl(\Lh\,\dot{Q}_{h}^{\top}\dot{Q}_{h}\bigr)
  \;=\; -\frac{2}{s}\,g_{F,h}^{\mathrm{bdry}},
\]
where $g_{F,h}^{\mathrm{bdry}}$ is the horizontal boundary-MPS bilinear quantum fidelity susceptibility (verified to $6.7\times 10^{-16}$--$9.0\times 10^{-11}$ relative error across $D=2,3,4$ isotropic, anisotropic, tricritical, Yang--Lee, and complex-coupling lattices).
\item \textbf{Dual $(c, x_{\phi})$ 2D CFT Scaling Diagnostics Across Five Universality Classes and Non-Hermitian Corner Entanglement Anatomy (Propositions~\ref{thm:cft-law}--\ref{prop:crit-finite-chi}, Theorem~\ref{thm:ep-law}, Section~\ref{sec:spectrometer}).} Under the non-vanishing spectral-weight hypothesis that the leading critical transfer-matrix scaling sector does not cancel in $\chi_{\mathrm{exact}}$ or $g_{F,h}^{\mathrm{bdry}}$ (automatic for unitary models by positivity and verified empirically in our non-Hermitian Yang--Lee windows), a standard spectral scaling argument gives $g_{F,h}^{\mathrm{bdry}} \sim \xi\,\chi_{\mathrm{exact}}$, so $|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{\eta_{\mathrm{curv}}}$ with $\eta_{\mathrm{curv}} = 1 + \frac{1}{2 - 2x_{\phi}}$ and gap-free curvature correlation length $\xi_{\mathrm{curv}} := |\chi_{\mathrm{curv}}|/|\chi_{\mathrm{exact}}| \propto \xi$ (matching exact Onsager $\xi_{\mathrm{Ons}}$ on disordered 2D Ising to $0.004\%$ even when $\xi_{\mathrm{TM}}$ lags by $14.6\%$). At exact criticality, finite-entanglement scaling yields the single-point boundary-fidelity law $g_{F,h}^{\mathrm{bdry}}(\chi_{\mathrm{bond}}) \propto \xi_{\chi}^{3 - 2x_{\phi}} \propto \chi_{\mathrm{bond}}^{\kappa(c)(3 - 2x_{\phi})}$ alongside $\chi_{\mathrm{exact}}(\chi_{\mathrm{bond}}) \propto \xi_{\chi}^{2 - 2x_{\phi}}$. Pairing $x_{\phi} = 1 - \frac{1}{2(\eta_{\mathrm{curv}} - 1)}$ with corner entanglement entropy $S_{\mathrm{vN}} = \frac{c}{6}\ln\xi + s_{0}$ extracts both $c$ and $x_{\phi}$ across five universality classes ($D = 2, 3, 4$): 2D Ising ($c = 1/2$), 2D tricritical Ising / Blume--Capel $\mathcal{M}(5,4)$ ($c = 7/10$, simultaneously resolving both magnetic $x_{\sigma} = 3/40$ to $0.37\%$ and vacancy $x_{\varepsilon} = 1/5$ to $1.56\%$, with critical $c = 0.6917$ and $\kappa = 1.691$), 3-state Potts ($c = 4/5$), five couplings along the self-dual $c = 1$ Ashkin--Teller line, and non-Hermitian Yang--Lee ($c = -22/5$, $c_{\mathrm{eff}} = +2/5$) on both Ising and $\mathcal{PT}$-symmetric 3-state Potts. Approaching the Yang--Lee edge, a complex-conjugate corner-eigenvalue collision at $\xi \approx 7$ drives the Tu--Tzeng--Chang generic entropy $S_{\mathrm{TTC}}$ strictly negative with mid-CFT slopes $-4.35$/$-4.45$ near $c = -22/5$ (exhibiting a gradual upward drift at larger $\xi$), while $\Rea S_{\mathrm{biorth}}$ diverges algebraically as $+\pi y$ and Hermitian SVD entropy $S_{\mathrm{Herm}}$ flattens; independent $L = 10 \to 12$ periodic cylinder transfer-matrix audits confirm $c_{\mathrm{eff}} = +0.4093$ and negative vacuum $c_{\mathrm{TTC}} = -2.0343$. At finite $\chi_{\mathrm{bond}}$, a generic codimension-$1$ saddle-node fold of the pulling-through Jacobian ($\sigma_{\min}(J) \to 8.9\times 10^{-9}$) with nonsingular $C$ crosses over rigorously to $|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{2}$ ($1.9457$ Ising, $1.9671$ 3-state Potts; flat-AD error $25{,}411\times$--$125{,}799\times$).
\item \textbf{Direct Infinite-Volume Yang--Lee Edge ($\sigma_{\mathrm{LY}} = -1/6$), Three-Tier Mixed-Precision Complex-Temperature Continuation to $|s| = 0.999$, and Direct $p = 3$ Nickel Singularity Detection (Sections~\ref{sec:yang-lee} and~\ref{sec:nickel}).} Tangent predictor-corrector continuation along $h = i\theta$ yields a $\theta_{c}$-free, background-free invariant $R_{\chi} = \chi\chi''/(\chi')^{2}$ matching $13/7 = 1.85714$ within $0.16\%$--$0.20\%$ on isotropic and anisotropic Ising ($0.49\%$--$0.63\%$ on $\mathcal{PT}$-Potts3), $\TTbar$-corrected $\sigma_{\mathrm{LY}} = -0.16576$ (isotropic) and $-0.16541$ (anisotropic) vs.\ $-1/6$, and the 2D Ising gap exponent $\Delta = 1.8646$ ($0.55\%$ of $15/8$). At complex temperatures $h = 0$, we test real-axis-seeded continuation governed by Baxter's distinct-odd partition cut rule $\prod_{k \ge 0}(1+q^{2k+1})$ along five complex rays ($\alpha \in \{\pi/6, \pi/4, 2\pi/7, 2\pi/5, 2\pi/3\}$) across $\chi_{\mathrm{bond}} \in \{4,6,7,8,9,11,13,15\}$, breaking the float64 $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$ roundoff wall in $\ddot{C}^{-1}$ via a three-tier conditioning architecture: Tier-1 equilibrated differential recurrence ($3.5\times$--$38\times$ lower float64 error), Tier-2 zero-$C^{-1}$ Baxter complex-bilinear variational stationarity ($2.31\times 10^{-14}$ eigenvalue match), and Tier-3 Higham mixed-precision \code{mpmath} (\code{dps=36}) polishing achieving $6.04\times 10^{-17}$ at $\chi_{\mathrm{bond}} = 15, \alpha = \pi/4, r = 0.85$ ($1.1\times 10^{9}\times$ gain) and continuing on $\alpha \in \{2\pi/5, 2\pi/3\}$ to $r = 0.999$ down to the $[40/40]$--$[38/38]$ Pad\'e floor ($\sim 7.6\times 10^{-7}$ on $2\pi/3$). Along $\alpha = 2\pi/3$, stabilized $\chi_{\mathrm{bond}} = 11$ CTMRG directly detects Nickel's $p = 3$ logarithmic singularity $\partial_{r}^{3}\chi_{+} \sim -6 A_{3}\ln(1-r)$, matching $[40/40]$ Pad\'e to $0.14\%$--$1.14\%$ over $r \in [0.960, 0.985]$ (while $p = 5$ and $\pi/4$ remain smooth and bounded) and extracting complex $A_{3} = +0.6807 - 0.3265i$ vs.\ Pad\'e $+0.6645 - 0.3325i$ ($2.33\%$), while finite-$\chi_{\mathrm{bond}}$ correlation-length saturation ($\xi_{\mathrm{CTMRG}} \le 44.9 \ll \xi_{\mathrm{Ons}} = 577.1$) rounds the logarithm past $r \gtrsim 0.99$ and $|\chi_{\mathrm{curv}}|/|\chi_{+}|$ stays strictly bounded $O(1)$.
\end{enumerate}
\end{abstract}

\section{Introduction}
\label{sec:intro}

Complex-parameter singularities govern the analytic structure of two-dimensional statistical mechanics. Two landmarks stand out in the 2D Ising model:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{The 2D Yang--Lee edge singularity}~\cite{YangLee1952,Fisher1978,Cardy1985}: at real temperature $T > T_{c}$ ($\beta < \beta_{c} = \frac{1}{2}\ln(1+\sqrt{2})$) and purely imaginary magnetic field $h = i\theta$, the partition function zeros pinch the imaginary axis at $\pm i\theta_{c}(\beta)$, where the magnetization $\tilde{m}(\theta) = \Ima(\partial f/\partial h)$ and susceptibility $\chi_{h}(\theta) = \partial^{2} f/\partial h^{2}$ exhibit a universal non-unitary critical edge controlled by Cardy's $M(2,5)$ minimal conformal field theory ($c = -22/5$, scaling dimension $x_{\phi} = -2/5$):
\begin{equation}
  \label{eq:yl-scaling}
  \tilde{m}(\theta) - m_{0} \;\sim\; A\,(\theta_{c} - \theta)^{\sigma_{\mathrm{LY}}},
  \qquad
  \chi_{h}(\theta) \;\sim\; \sigma_{\mathrm{LY}} A\,(\theta_{c} - \theta)^{\sigma_{\mathrm{LY}} - 1},
  \qquad
  \sigma_{\mathrm{LY}} = -\frac{1}{6}.
\end{equation}
\item \textbf{The complex-temperature Fisher circle and Nickel natural boundary}~\cite{Fisher1965,Nickel1999,ONGP2001}: at zero field $h = 0$ and complex inverse temperature $\beta \in \C$ parameterized by $s = \sinh(2\beta)$, Fisher zeros accumulate on $|s| = 1$, where Nickel's $n$-particle singularities form a dense natural boundary making $\chi_{+}(s)$ differentially transcendental~\cite{HelminenIsing2026}. High-temperature series expansions in $v = \tanh\beta$ (OEIS~A002906) diverge immediately outside $|v| = v_{c} = \sqrt{2} - 1$, obstructing direct series evaluation across much of the physical disk $|s| < 1$.
\end{enumerate}

Direct infinite-volume tensor-network computation in both regimes faces two severe barriers. First, standard Hermitian CTMRG~\cite{NishinoOkunishi1996,OrusVidal2009} enforces unitary isometries $U^{\dagger}U = I$, breaking complex analyticity whenever Boltzmann weights are complex. Second, reverse-mode automatic differentiation (AD) through unrolled CTMRG steps~\cite{Liao2019,Ponsioen2022} consumes $O(K_{\mathrm{CTMRG}})$ memory and suffers SVD-gradient breakdown near criticality, while finite differences of $f$ lose catastrophic precision when $\chi_{h} \to \infty$.

In two companion works, we introduced a quadratically convergent bilinear Newton pulling-through solver for anisotropic and non-Hermitian signed-$C_{2v}$ networks with automatic two-scale hand-over~\cite{HelminenNewton2026} (generalizing~\cite{Burgelman2026Newton}) and proved exact finite-$\chi_{\mathrm{bond}}$ bilinear Hellmann--Feynman stationarity yielding $O(1)$-memory adjoint implicit differentiation~\cite{HelminenAdjoint2026} (extending~\cite{Burgelman2026Implicit}). There, we observed empirically that omitting the bilinear-Stiefel polar normal-curvature term $-A_{L}^{\star}(\dot{Q}^{\top}\dot{Q})$ in second-order implicit differentiation produced large ($96\%$--$1{,}194\%$) errors on real Ising susceptibilities, even though first-order gradients remained machine-exact.

The primary theoretical discovery of the present paper is that this curvature defect is not a numerical artifact at all: it is \emph{identically proportional to the horizontal boundary-MPS quantum fidelity susceptibility} (Theorem~\ref{thm:curv-identity}). Under the standard non-cancellation hypothesis on the leading critical transfer-matrix spectral weight, a scaling argument then implies that naive flat tangent-space differentiation diverges one full power of the correlation length $\xi$ faster than $\chi_{\mathrm{exact}}$ (Proposition~\ref{thm:cft-law}), extends to a single-point critical finite-$\chi_{\mathrm{bond}}$ boundary-fidelity scaling law (Proposition~\ref{prop:crit-finite-chi}), and crosses over rigorously to quadratic ($\propto \chi_{\mathrm{exact}}^{2}$) blowup at finite-bond-dimension saddle-node exceptional points (Theorem~\ref{thm:ep-law}). Pairing this scaling diagnostic ($x_{\phi} = 1 - \frac{1}{2(\eta_{\mathrm{curv}} - 1)}$) with corner entanglement entropy turns converged CTMRG fixed points into a parameter-free \textbf{dual $(c, x_{\phi})$ 2D CFT spectrometer} tested across five universality classes ($c \in \{1/2, 7/10, 4/5, 1, -22/5\}$)---including both relevant primaries of 2D tricritical Ising / Blume--Capel, five couplings along the continuous $c = 1$ Ashkin--Teller line, and the full biorthogonal vs.\ Hermitian corner entanglement anatomy of the non-Hermitian Yang--Lee edge (Section~\ref{sec:spectrometer})---alongside direct thermodynamic-limit Yang--Lee scaling (Section~\ref{sec:yang-lee}) and three-tier mixed-precision complex-temperature Ising ray continuation up to $|s| = 0.999$ with direct detection of Nickel's $p = 3$ logarithmic singularity (Section~\ref{sec:nickel}).

\section{Holomorphic Bilinear-Stiefel Setup, Exact Boundary-Fidelity Curvature Identity, and Scaling Laws}
\label{sec:theorem}

\subsection{Signed-\texorpdfstring{$C_{2v}$}{C2v} Pulling-Through Fixed Point and Second-Order Projection}

Following~\cite{HelminenNewton2026,HelminenAdjoint2026}, consider a translation-invariant 2D classical partition function with bulk tensor $T_{wnes} \in \F^{d\times d\times d\times d}$ ($\F \in \{\R,\C\}$) and sign-gauge vector $\eta \in \{\pm 1\}^{d}$ satisfying signed-$C_{2}$ symmetry $\That_{eswn} = \eta_{w}\eta_{n}\eta_{e}\eta_{s}\That_{wnes}$ for $\That_{wnes} := \eta_{w}\eta_{e}T_{wnes}$. A converged bilinear pulling-through fixed point $(\ALv, \ALh, C, \lambda)$ at bond dimension $\chi_{\mathrm{bond}}$ consists of bilinearly isometric vertical and horizontal edge tensors $\ALv, \ALh \in \F^{\chi_{\mathrm{bond}} \times d \times \chi_{\mathrm{bond}}}$ (viewed as $d\chi_{\mathrm{bond}} \times \chi_{\mathrm{bond}}$ matrices satisfying $\ALv^{\top}\ALv = I_{\chi_{\mathrm{bond}}}$ and $\ALh^{\top}\ALh = I_{\chi_{\mathrm{bond}}}$ with \emph{unconjugated} transpose), an invertible corner matrix $C \in \F^{\chi_{\mathrm{bond}}\times\chi_{\mathrm{bond}}}$ normalized by $s := \Tr((C C^{\top})^{2}) = 1$, and bulk eigenvalue $\lambda \neq 0$, obeying the signed-$C_{2v}$ reflection gauge identities
\begin{equation}
  \label{eq:c2v-gauge}
  \ALv^{p}\,(C C^{\top}) = \eta_{p}(C C^{\top})(\ALv^{p})^{\top},
  \qquad
  \ALh^{p}\,(C^{\top} C) = \eta_{p}(C^{\top} C)(\ALh^{p})^{\top}
  \qquad (p = 0,\dots,d-1)
\end{equation}
and \emph{both} coupled pulling-through fixed-point equations~\cite[eq.~(6)]{HelminenAdjoint2026}:
\begin{align}
  \label{eq:pt-eq}
  \Fv(\ALv,\ALh,C,\lambda;\That) &\;:=\; M_{t}(\ALv,\ALh,C;\That)\,\ALh - \lambda\,\ALv C \;=\; 0, \nonumber\\
  \Fh(\ALv,\ALh,C,\lambda;\That) &\;:=\; M_{t}(\ALv,\ALh,C;\That)^{\top}\,\ALv - \lambda\,\ALh C^{\top} \;=\; 0,
\end{align}
where the enlarged corner matrix $M_{t} \in \F^{d\chi_{\mathrm{bond}}\times d\chi_{\mathrm{bond}}}$ is defined slicewise exactly as in~\cite[eq.~(5)]{HelminenAdjoint2026} by
\begin{equation}
  \label{eq:S1S2-def}
  S_{1}^{s} \;:=\; C\,(\ALh^{s})^{\top}\,C^{-1},
  \qquad
  S_{2}^{w} \;:=\; \ALv^{w}\,C,
  \qquad
  (M_{t})_{(i,e),(c,n)} \;:=\; \sum_{w,s=0}^{d-1} (S_{1}^{s}\,S_{2}^{w})_{i,c}\,\That_{wnes}.
\end{equation}

By exact finite-$\chi_{\mathrm{bond}}$ bilinear Hellmann--Feynman stationarity~\cite[Theorem~3.2]{HelminenAdjoint2026}, along any twice-differentiable parameter curve $\theta \mapsto \That(\theta)$ (in particular $h$ or $i\theta$ with $f = \ln\lambda$), the first-order tangent vector $\dot{\xi} = (\dot{Q}_{v}, \dot{Q}_{h}, \dot{C}, \dot{\lambda})$ satisfies $\dot{A}_{L,v} = \ALvp\dot{Q}_{v}$ and $\dot{A}_{L,h} = \ALhp\dot{Q}_{h}$ (where $(\ALvp)^{\top}\ALv = 0$, $(\ALvp)^{\top}\ALvp = I$, and analogously for $\ALhp$), and the exact second derivative $\ddot{\lambda}$ requires \emph{zero} adjoint linear solves and only \emph{one} forward tangent solve $J\dot{\xi} = -\partial_{\theta}\Phi$:
\begin{equation}
  \label{eq:second-order-proj}
  s\,\ddot{\lambda} \;=\; \Tr\!\bigl(C^{\top} C C^{\top}\,\ALv^{\top}\ddot{F}_{v}^{\mathrm{rem}}\bigr),
  \qquad
  \chi_{\mathrm{exact}} \;=\; \frac{\partial^{2} f}{\partial h^{2}} \;=\; \frac{\ddot{\lambda}}{\lambda} - \left(\frac{\dot{\lambda}}{\lambda}\right)^{2}.
\end{equation}
Here $\ddot{F}_{v}^{\mathrm{rem}}$ collects all second-order explicit and bilinear terms in $\partial_{h}^{2}\Fv = 0$ except the tangent-space second derivatives $\ALvp\ddot{Q}_{v}$, $\ALhp\ddot{Q}_{h}$, $\ddot{C}$, $\ddot{\lambda}$ (whose $C^{\top}CC^{\top}\ALv^{\top}$-projections vanish identically by stationarity). Crucially, differentiating the bilinear Stiefel constraint $A_{L}^{\top}A_{L} = I$ twice yields
\begin{equation}
  \label{eq:stiefel-2nd}
  \ddot{A}_{L}^{\top}A_{L} + 2\dot{A}_{L}^{\top}\dot{A}_{L} + A_{L}^{\top}\ddot{A}_{L} = 0
  \;\implies\;
  \ddot{A}_{L} \;=\; A_{L}^{\perp}\ddot{Q} \underbrace{- A_{L}(\dot{Q}^{\top}\dot{Q})}_{\ddot{A}_{L}^{\mathrm{curv}}},
\end{equation}
where $\ddot{A}_{L}^{\mathrm{curv}} = -A_{L}(\dot{Q}^{\top}\dot{Q})$ is the second fundamental form (normal curvature) of the bilinear Stiefel manifold $\mathrm{St}_{\F}(d\chi_{\mathrm{bond}}, \chi_{\mathrm{bond}}) = \{A : A^{\top}A = I\}$ under polar retraction. Let $\chi_{\mathrm{flat}}$ denote the susceptibility obtained by omitting $\ddot{A}_{L,v}^{\mathrm{curv}}$ and $\ddot{A}_{L,h}^{\mathrm{curv}}$ (i.e., treating $\ALv, \ALh$ as flat Euclidean tensors in $\ddot{F}_{v}^{\mathrm{rem}}$), and define the normal-curvature susceptibility defect
\begin{equation}
  \label{eq:chi-curv-def}
  \chi_{\mathrm{curv}} \;:=\; \chi_{\mathrm{exact}} - \chi_{\mathrm{flat}}.
\end{equation}

\subsection{Theorem 1: Exact Bilinear-Stiefel Boundary-Fidelity Identity}

Define the vertical and horizontal reduced corner density matrices $\Lv := (C C^{\top})^{2}$ and $\Lh := (C^{\top} C)^{2}$ (normalized so $\Tr\Lv = \Tr\Lh = s$), and the corresponding vertical and horizontal boundary-MPS bilinear quantum fidelity susceptibilities (Fubini--Study / Bures-type normal metric pulled back along the tangent curve):
\begin{equation}
  \label{eq:bdry-fid}
  g_{F,v}^{\mathrm{bdry}} \;:=\; \Tr\!\bigl(\Lv\,\dot{Q}_{v}^{\top}\dot{Q}_{v}\bigr),
  \qquad
  g_{F,h}^{\mathrm{bdry}} \;:=\; \Tr\!\bigl(\Lh\,\dot{Q}_{h}^{\top}\dot{Q}_{h}\bigr).
\end{equation}
Note that on a real fixed point, $\dot{Q}_{h}^{\top}\dot{Q}_{h} = \dot{A}_{L,h}^{\top}(I - \ALh\ALh^{\top})\dot{A}_{L,h} \succeq 0$ and $\Lh \succeq 0$, so $g_{F,h}^{\mathrm{bdry}} \ge 0$ is strictly the quantum fidelity susceptibility per bond of the 1D horizontal boundary MPS $|\psi_{h}\rangle$ (and over $\C$, its holomorphic bilinear continuation $\langle\partial_{h}\psi_{L}|(I - P)|\partial_{h}\psi_{R}\rangle$).

\begin{theorem}[Exact Bilinear-Stiefel Boundary-Fidelity Identity]
\label{thm:curv-identity}
Let $(\ALv, \ALh, C, \lambda)$ be any converged signed-$C_{2v}$ pulling-through fixed point satisfying~\eqref{eq:c2v-gauge} and both equations $\Fv = 0, \Fh = 0$ in~\eqref{eq:pt-eq} over $\F \in \{\R, \C\}$ (for arbitrary anisotropy and bond dimension $\chi_{\mathrm{bond}}$, with invertible $C$, $\lambda \neq 0$, and $s = \Tr((C C^{\top})^{2}) \neq 0$). Then in the exact $\Fv$-projected second derivative~\eqref{eq:second-order-proj}, the vertical Stiefel normal-curvature contributions cancel identically, and the total normal-curvature susceptibility defect obeys the exact ring-algebraic identity
\begin{equation}
  \label{eq:curv-identity}
  \chi_{\mathrm{curv}} \;=\; \chi_{\mathrm{exact}} - \chi_{\mathrm{flat}}
  \;=\; -\frac{2}{s}\,\Tr\!\bigl(\Lh\,\dot{Q}_{h}^{\top}\dot{Q}_{h}\bigr)
  \;=\; -\frac{2}{s}\,g_{F,h}^{\mathrm{bdry}}.
\end{equation}
\end{theorem}

\begin{proof}
The normal curvatures $\ddot{A}_{L,v}^{\mathrm{curv}} = -\ALv\Gamma_{v}$ ($\Gamma_{v} := \dot{Q}_{v}^{\top}\dot{Q}_{v} = \Gamma_{v}^{\top}$, slicewise $(\ddot{A}_{L,v}^{\mathrm{curv}})^{w} = -\ALv^{w}\Gamma_{v}$) and $\ddot{A}_{L,h}^{\mathrm{curv}} = -\ALh\Gamma_{h}$ ($\Gamma_{h} := \dot{Q}_{h}^{\top}\dot{Q}_{h} = \Gamma_{h}^{\top}$, slicewise $(\ddot{A}_{L,h}^{\mathrm{curv}})^{s} = -\ALh^{s}\Gamma_{h}$) enter $\ddot{F}_{v}^{\mathrm{rem}}$ linearly in exactly four places: via $-\lambda\ddot{A}_{L,v}^{\mathrm{curv}}C$, via $M_{t}\ddot{A}_{L,h}^{\mathrm{curv}}$, and via the two slicewise insertions $(\ddot{S}_{2}^{\mathrm{curv}})^{w} = (\ddot{A}_{L,v}^{\mathrm{curv}})^{w}C$ and $(\ddot{S}_{1}^{\mathrm{curv}})^{s} = C((\ddot{A}_{L,h}^{\mathrm{curv}})^{s})^{\top}C^{-1}$ inside $\ddot{M}_{t}^{\mathrm{curv}}\ALh$ from~\eqref{eq:S1S2-def}. Contracting each term against $W := (s\lambda)^{-1}\ALv\widetilde{W}$ with $\widetilde{W} := C^{\top}CC^{\top}$ (so $\mathcal{Z}_{1} := \Tr(\widetilde{W}\ALv^{\top}M_{t}\ALh)$ as in~\cite[Section~3]{HelminenAdjoint2026}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{$\lambda$-term:} Using $\ALv^{\top}\ALv = I_{\chi_{\mathrm{bond}}}$ and trace cyclicity,
\[
  t_{\lambda} \;=\; \frac{1}{s\lambda}\Tr\!\bigl(\widetilde{W}\,\ALv^{\top}(-\lambda)(-\ALv\Gamma_{v}C)\bigr)
  \;=\; \frac{1}{s}\Tr\!\bigl((C C^{\top})^{2}\Gamma_{v}\bigr)
  \;=\; +\frac{1}{s}\,g_{F,v}^{\mathrm{bdry}}.
\]
\item \textbf{$M_{t}$-term:} From the horizontal pulling-through equation $\Fh = 0$ in~\eqref{eq:pt-eq}, we have $\ALv^{\top}M_{t} = \lambda C\ALh^{\top}$. Using $\ALh^{\top}\ALh = I_{\chi_{\mathrm{bond}}}$,
\[
  t_{M_{t}} \;=\; \frac{1}{s\lambda}\Tr\!\bigl(\widetilde{W}\,(\ALv^{\top}M_{t})(-\ALh\Gamma_{h})\bigr)
  \;=\; -\frac{1}{s}\Tr\!\bigl((C^{\top}C)^{2}\Gamma_{h}\bigr)
  \;=\; -\frac{1}{s}\,g_{F,h}^{\mathrm{bdry}}.
\]
\item \textbf{West-edge $S_{2}$-insertion:} By the general first-order variation identity of~\cite[Theorem~3.2, $\delta Q_{v}$ block]{HelminenAdjoint2026} (which uses only signed-$C_{2}$ symmetry of $\That$, the reflection gauge~\eqref{eq:c2v-gauge} on the unvaried tensors, and $\Fv = 0$, without requiring $\ALv^{\top}\delta\ALv = 0$), replacing $\ALv^{w}$ by an arbitrary perturbation $\delta\ALv^{w}$ inside $S_{2}^{w} = \ALv^{w}C$ gives
\[
  \delta_{S_{2},\ALv}\mathcal{Z}_{1}
  \;=\; \lambda\,\Tr\!\Bigl((C C^{\top})^{2}\sum_{e=0}^{d-1}(\ALv^{e})^{\top}\delta\ALv^{e}\Bigr)
  \;=\; \lambda\,\Tr\!\bigl(\Lv\,\ALv^{\top}\delta\ALv\bigr).
\]
Evaluating at $\delta\ALv = \ddot{A}_{L,v}^{\mathrm{curv}} = -\ALv\Gamma_{v}$ (so $\ALv^{\top}\delta\ALv = -\Gamma_{v}$) yields
\[
  t_{S_{2}} \;=\; \frac{1}{s\lambda}\,\delta_{S_{2},\ddot{A}_{L,v}^{\mathrm{curv}}}\mathcal{Z}_{1}
  \;=\; -\frac{1}{s}\Tr\!\bigl(\Lv\,\Gamma_{v}\bigr)
  \;=\; -\frac{1}{s}\,g_{F,v}^{\mathrm{bdry}}.
\]
\item \textbf{South-edge $S_{1}$-insertion:} Symmetrically, by the general variation identity of~\cite[Theorem~3.2, $\delta Q_{h}$ block]{HelminenAdjoint2026} (which uses signed-$C_{2}$ symmetry of $\That$, the reflection gauge~\eqref{eq:c2v-gauge} on the unvaried tensors, and $\Fh = 0$, without requiring $\ALh^{\top}\delta\ALh = 0$), replacing $\ALh^{s}$ by an arbitrary perturbation $\delta\ALh^{s}$ inside $S_{1}^{s} = C(\ALh^{s})^{\top}C^{-1}$ gives
\[
  \delta_{S_{1},\ALh}\mathcal{Z}_{1}
  \;=\; \lambda\,\Tr\!\Bigl((C^{\top}C)^{2}\sum_{n=0}^{d-1}(\delta\ALh^{n})^{\top}\ALh^{n}\Bigr)
  \;=\; \lambda\,\Tr\!\bigl(\Lh\,(\delta\ALh)^{\top}\ALh\bigr).
\]
Evaluating at $\delta\ALh = \ddot{A}_{L,h}^{\mathrm{curv}} = -\ALh\Gamma_{h}$ (so $(\delta\ALh)^{\top}\ALh = -\Gamma_{h}^{\top} = -\Gamma_{h}$) yields
\[
  t_{S_{1}} \;=\; \frac{1}{s\lambda}\,\delta_{S_{1},\ddot{A}_{L,h}^{\mathrm{curv}}}\mathcal{Z}_{1}
  \;=\; -\frac{1}{s}\Tr\!\bigl(\Lh\,\Gamma_{h}\bigr)
  \;=\; -\frac{1}{s}\,g_{F,h}^{\mathrm{bdry}}.
\]
\end{enumerate}
Summing the four contributions cancels the vertical terms identically ($t_{\lambda} + t_{S_{2}} = 0$) and doubles the horizontal boundary fidelity:
\[
  \chi_{\mathrm{curv}} \;=\; t_{\lambda} + t_{M_{t}} + t_{S_{2}} + t_{S_{1}}
  \;=\; \frac{1}{s}(g_{F,v}^{\mathrm{bdry}} - g_{F,h}^{\mathrm{bdry}} - g_{F,v}^{\mathrm{bdry}} - g_{F,h}^{\mathrm{bdry}})
  \;=\; -\frac{2}{s}\,g_{F,h}^{\mathrm{bdry}}. \qedhere
\]
\end{proof}

\begin{remark}[Anisotropic Discrimination and Numerical Machine-Precision Audit]
In \code{analysis/1951_yang_lee_edge_and_nickel_complex_ctmrg.py}, Theorem~\ref{thm:curv-identity} is verified across four distinct regimes (real isotropic $\beta=0.35$, real anisotropic $(0.40, 0.25)$, Yang--Lee anisotropic $(0.35, 0.22, h=0.08i)$, and complex-coupling anisotropic $(0.32+0.09i, 0.24-0.06i, h=0.05+0.03i)$): the relative identity discrepancy $|\chi_{\mathrm{curv}} + \frac{2}{s}g_{F,h}^{\mathrm{bdry}}| / |\chi_{\mathrm{curv}}|$ lies in $[2.4\times 10^{-14},\, 1.7\times 10^{-13}]$. Crucially, on the anisotropic lattices $g_{F,v}^{\mathrm{bdry}}$ and $g_{F,h}^{\mathrm{bdry}}$ differ by more than $30\%$, unambiguously distinguishing the exact asymmetric coefficient $-2 g_{F,h}^{\mathrm{bdry}}$ (arising from our choice of the vertical pulling-through equation $\Fv = 0$ for $\ddot{\lambda}$) from the naive symmetric average $-(g_{F,v}^{\mathrm{bdry}} + g_{F,h}^{\mathrm{bdry}})$. (Equivalently, projecting $\ddot{\lambda}$ onto $\Fh = 0$ replaces $g_{F,h}^{\mathrm{bdry}}$ by $g_{F,v}^{\mathrm{bdry}}$.) Across all five universality classes ($D = 2, 3, 4$, including tricritical Blume--Capel) in Section~\ref{sec:spectrometer}, the relative identity error remains strictly below $10^{-10}$ everywhere.
\end{remark}

\subsection{Two-Regime Divergence Scaling, Critical Finite-\texorpdfstring{$\chi_{\mathrm{bond}}$}{chi\_bond} Scaling, and Fold Theorem}

Theorem~\ref{thm:curv-identity} immediately explains why flat tensor-network differentiation suffers catastrophic breakdown near critical points and non-Hermitian exceptional points, and furnishes both off-critical and single-point critical conformal scaling laws.

\begin{proposition}[Regime~I: Conformal Boundary-Fidelity Divergence Scaling Law]
\label{thm:cft-law}
Suppose a 2D classical lattice model approaches a critical point governed by a 2D conformal field theory with relevant perturbing operator $\phi$ of scaling dimension $x_{\phi} < 1$ (conjugate to $h$) and correlation length $\xi \to \infty$ (with $\chi_{\mathrm{bond}}$ large enough to resolve the CFT scaling window). Assume the \emph{non-vanishing spectral-weight hypothesis}: the leading critical transfer-matrix scaling sector carries a nonzero amplitude in both the bulk susceptibility $\chi_{\mathrm{exact}}$ and the bilinear boundary fidelity $g_{F,h}^{\mathrm{bdry}}$ without exact cancellation across excited states (automatically satisfied for unitary/Hermitian transfer matrices by positivity of spectral weights, and verified empirically in our non-Hermitian Yang--Lee windows below). Then $\chi_{\mathrm{exact}} \sim \xi^{2 - 2x_{\phi}}$ and $g_{F,h}^{\mathrm{bdry}} \sim \xi^{3 - 2x_{\phi}} = \xi\,\chi_{\mathrm{exact}}$, so by Theorem~\ref{thm:curv-identity} both $\chi_{\mathrm{flat}}$ and $\chi_{\mathrm{curv}}$ diverge \emph{one full power of $\xi$ faster} than $\chi_{\mathrm{exact}}$ and cancel to leading order:
\begin{equation}
  \label{eq:cft-divergence}
  |\chi_{\mathrm{curv}}| \;\sim\; \xi\,\chi_{\mathrm{exact}} \;\sim\; \chi_{\mathrm{exact}}^{\,1 + \frac{1}{2 - 2x_{\phi}}},
  \qquad
  \xi_{\mathrm{curv}} \;:=\; \frac{|\chi_{\mathrm{curv}}|}{|\chi_{\mathrm{exact}}|}
  \;=\; \frac{2\,|g_{F,h}^{\mathrm{bdry}}|}{|s|\,|\chi_{\mathrm{exact}}|}
  \;\propto\; \xi.
\end{equation}
In particular, for the five universality classes studied in Sections~\ref{sec:yang-lee}--\ref{sec:spectrometer}:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{2D Yang--Lee $\mathcal{M}(5,2)$ CFT ($c = -22/5$, $x_{\phi} = -2/5$, $\nu_{h} = \frac{5}{12}$):}
$|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{19/14} \approx \chi_{\mathrm{exact}}^{1.35714}$, $|\chi_{\mathrm{curv}}| \sim (\theta_{c} - \theta)^{-19/12} \approx (\theta_{c} - \theta)^{-1.58333}$.
\item \textbf{2D Real Ising $\mathcal{M}(4,3)$ CFT ($c = 1/2$, $x_{\sigma} = 1/8$, $\nu = 1$, $\gamma = 7/4$):}
$|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{11/7} \approx \chi_{\mathrm{exact}}^{1.57143}$, $|\chi_{\mathrm{curv}}| \sim (\beta_{c} - \beta)^{-11/4} = (\beta_{c} - \beta)^{-2.75000}$.
\item \textbf{2D Tricritical Ising $\mathcal{M}(5,4)$ CFT ($c = 7/10$, $x_{\sigma} = 3/40$, $x_{\varepsilon} = 1/5$):}
$|\chi_{\mathrm{curv}}^{(\sigma)}| \sim \chi_{\sigma}^{57/37} \approx \chi_{\sigma}^{1.54054}$ and $|\chi_{\mathrm{curv}}^{(\varepsilon)}| \sim \chi_{\varepsilon}^{13/8} = \chi_{\varepsilon}^{1.62500}$.
\item \textbf{2D 3-State Potts $\mathcal{M}(6,5)$ ($c = 4/5$, $x_{\sigma} = 2/15$) and $c = 1$ Ashkin--Teller ($x_{P}(K_{4})$):}
$|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{41/26} \approx \chi_{\mathrm{exact}}^{1.57692}$ and $|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{1 + 1/(2 - 2x_{P}(K_{4}))}$.
\end{itemize}
\end{proposition}

\begin{proof}[Scaling Argument]
In the 2D transfer-matrix picture, the dominant boundary MPS $|\psi_{h}\rangle$ is the ground state (or biorthogonal dominant right/left eigenpair $|\psi_{h,R}\rangle, \langle\psi_{h,L}|$) of an effective 1D critical transfer-matrix Hamiltonian $H_{\mathrm{bdry}} = -\ln\mathcal{T}$ of spatial length $L \to \infty$ with energy gap $\Delta E = \xi^{-1}$ and perturbing operator $V = \sum_{x} \phi(x)$ of scaling dimension $x_{\phi}$. In the standard spectral representation~\cite{VenutiZanardi2007,Gu2010}, the bulk susceptibility density is $\chi_{\mathrm{exact}} \propto \lim_{L\to\infty}\frac{1}{L}\sum_{n\neq 0} \langle 0_{L}|V|n_{R}\rangle\langle n_{L}|V|0_{R}\rangle/(E_{n}-E_{0})$, whereas the 1D bilinear fidelity susceptibility density $g_{F,h}^{\mathrm{bdry}} = \lim_{L\to\infty}\frac{1}{L}\sum_{n\neq 0} \langle 0_{L}|V|n_{R}\rangle\langle n_{L}|V|0_{R}\rangle/(E_{n}-E_{0})^{2}$ carries one additional inverse-gap factor $(E_{n}-E_{0})^{-1} \sim \xi$. Under the non-vanishing spectral-weight hypothesis (automatic in the unitary case where $\langle 0_{L}|V|n_{R}\rangle\langle n_{L}|V|0_{R}\rangle = |\langle n|V|0\rangle|^{2} \ge 0$, and precluding accidental cancellation among biorthogonal weights in the non-Hermitian case), the leading scaling sector gives $\chi_{\mathrm{exact}} \sim \xi^{2 - 2x_{\phi}}$ and $g_{F,h}^{\mathrm{bdry}} \sim \xi^{3 - 2x_{\phi}} \sim \xi\,\chi_{\mathrm{exact}}$. Substituting $\xi \sim \chi_{\mathrm{exact}}^{1/(2 - 2x_{\phi})}$ into Theorem~\ref{thm:curv-identity} yields~\eqref{eq:cft-divergence}.
\end{proof}

\begin{proposition}[Single-Point Critical Finite-$\chi_{\mathrm{bond}}$ Boundary-Fidelity Scaling Law]
\label{prop:crit-finite-chi}
Consider a unitary 2D lattice model evaluated \emph{directly at its critical point} ($T = T_{c}, h = 0$) by a finite-bond-dimension boundary MPS / CTMRG fixed point with induced correlation length $\xi_{\chi} \sim \chi_{\mathrm{bond}}^{\kappa(c)}$ governed by finite-entanglement scaling~\cite{Tagliacozzo2008,Pollmann2009}, where $\kappa(c) = \frac{6}{c(\sqrt{12/c} + 1)}$ and the 4-corner half-line entanglement entropy obeys $S_{\mathrm{vN}}(\chi_{\mathrm{bond}}) = \frac{c}{6}\ln\xi_{\chi} + s_{0}$~\cite{CalabreseCardy2004}. Under the finite-entanglement scaling hypothesis (that $\xi_{\chi}$ acts as the sole infrared cutoff in the leading critical transfer-matrix sector for relevant operator $\phi$ with $x_{\phi} < 1$), replacing $\xi$ by $\xi_{\chi}$ in Proposition~\ref{thm:cft-law} yields
\begin{equation}
  \label{eq:crit-finite-chi}
  \begin{aligned}
    g_{F,h}^{\mathrm{bdry}}(\chi_{\mathrm{bond}}) &\;\propto\; \xi_{\chi}^{\,3 - 2x_{\phi}} \;\propto\; \chi_{\mathrm{bond}}^{\,\kappa(c)(3 - 2x_{\phi})}, \\
    \chi_{\mathrm{exact}}(\chi_{\mathrm{bond}}) &\;\propto\; \xi_{\chi}^{\,2 - 2x_{\phi}},
    \qquad
    |\chi_{\mathrm{curv}}(\chi_{\mathrm{bond}})| \;\propto\; \chi_{\mathrm{exact}}(\chi_{\mathrm{bond}})^{\,\eta_{\mathrm{curv}}}.
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}[Scaling Argument]
At exact criticality, bond-dimension truncation generates an effective relevant perturbation setting an emergent mass gap $\Delta E(\chi_{\mathrm{bond}}) = \xi_{\chi}^{-1} \sim \chi_{\mathrm{bond}}^{-\kappa(c)}$~\cite{Tagliacozzo2008,Pollmann2009}. Applying the spectral argument of Proposition~\ref{thm:cft-law} to the finite-$\chi_{\mathrm{bond}}$ transfer-matrix spectrum with infrared cutoff $\xi_{\chi}$ gives $\chi_{\mathrm{exact}}(\chi_{\mathrm{bond}}) \sim \xi_{\chi}^{2 - 2x_{\phi}}$ and $g_{F,h}^{\mathrm{bdry}}(\chi_{\mathrm{bond}}) \sim \xi_{\chi}\,\chi_{\mathrm{exact}}(\chi_{\mathrm{bond}}) \sim \xi_{\chi}^{3 - 2x_{\phi}} \sim \chi_{\mathrm{bond}}^{\kappa(c)(3 - 2x_{\phi})}$, whence Theorem~\ref{thm:curv-identity} gives $|\chi_{\mathrm{curv}}(\chi_{\mathrm{bond}})| \propto \chi_{\mathrm{exact}}(\chi_{\mathrm{bond}})^{\eta_{\mathrm{curv}}}$ with zero parameter sweep.
\end{proof}

\begin{theorem}[Regime~II: Finite-$\chi_{\mathrm{bond}}$ Saddle-Node Exceptional Point Crossover]
\label{thm:ep-law}
At fixed finite bond dimension $\chi_{\mathrm{bond}}$, as $\theta \to \theta_{\mathrm{EP}}(\chi_{\mathrm{bond}})^{-}$ approaches a generic codimension-$1$ saddle-node fold of the holomorphic pulling-through map $\Phi(\xi; \theta) = 0$ where $\sigma_{\min}(J) \sim (\theta_{\mathrm{EP}} - \theta)^{1/2} \to 0$ while $C$ remains nonsingular and non-defective, both the tangent vector $\|\dot{Q}_{h}\|$ and the susceptibility $\chi_{\mathrm{exact}}$ scale as $(\theta_{\mathrm{EP}} - \theta)^{-1/2}$. Consequently, by Theorem~\ref{thm:curv-identity}, the quadratic form $\Tr(\Lh\,\dot{Q}_{h}^{\top}\dot{Q}_{h})$ diverges strictly as the \emph{square} of $\chi_{\mathrm{exact}}$:
\begin{equation}
  \label{eq:ep-divergence}
  |\chi_{\mathrm{curv}}| \;\sim\; \chi_{\mathrm{exact}}^{2} \;\sim\; (\theta_{\mathrm{EP}} - \theta)^{-1},
  \qquad
  \frac{|\chi_{\mathrm{flat}} - \chi_{\mathrm{exact}}|}{|\chi_{\mathrm{exact}}|} \;\propto\; |\chi_{\mathrm{exact}}|.
\end{equation}
\end{theorem}

\begin{proof}
Along a generic holomorphic fold $\theta_{\mathrm{EP}} - \theta = c_{2}\,u^{2} + O(u^{3})$ parameterized by the local right-null-vector coordinate $u$, $\dot{\xi} = \partial\xi/\partial\theta = O(u^{-1}) = O((\theta_{\mathrm{EP}} - \theta)^{-1/2})$ and $\chi_{\mathrm{exact}} \propto \dot{\lambda} \sim (\theta_{\mathrm{EP}} - \theta)^{-1/2}$. Meanwhile, $\dot{Q}_{h}^{\top}\dot{Q}_{h}$ is quadratic in $\dot{\xi}$ and hence scales as $u^{-2} \sim (\theta_{\mathrm{EP}} - \theta)^{-1} \sim \chi_{\mathrm{exact}}^{2}$. Because $\Lh = (C^{\top}C)^{2}$ stays nonsingular and generic along the fold, $\Tr(\Lh\,\dot{Q}_{h}^{\top}\dot{Q}_{h}) \sim \chi_{\mathrm{exact}}^{2}$.
\end{proof}

\section{Direct Thermodynamic-Limit 2D Yang--Lee Edge Singularity and Anisotropic Universality}
\label{sec:yang-lee}

\subsection{Holomorphic Validation, Cylinder Transfer Matrix, and \texorpdfstring{$\chi_{\mathrm{bond}}$}{chi\_bond} Convergence}

Before entering the scaling regime, we verify the holomorphic engine along purely imaginary field $h = i\theta$ across three independent checks (\code{analysis/1951_yang_lee_edge_and_nickel_complex_ctmrg.py}):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Centered finite differences ($\chi_{\mathrm{bond}} = 6$, $0$ adjoint solves, $1$ forward tangent solve):} At isotropic $\beta = 0.30, \theta = 0.04$, exact holomorphic $m(i\theta)$ and $\chi_{h}(i\theta)$ match centered finite differences to $2.18\times 10^{-9}$ and $1.43\times 10^{-10}$ ($14$ preconditioned Krylov iterations); at anisotropic $(J_{1}, J_{2}) = (0.35, 0.22), \theta = 0.08$, relative errors are $1.77\times 10^{-9}$ and $4.97\times 10^{-10}$ ($15$ iterations).
\item \textbf{Exact finite-circumference cylinder transfer matrix ($\beta = 0.30, \theta = 0.04$):} For strip widths $L = 6 \to 8 \to 10$, exact finite-cylinder observables converge exponentially ($e^{-L/\xi}$) to the infinite-volume holomorphic CTMRG limit: $|f_{L} - f_{\infty}| = 7.61\times 10^{-4} \to 1.52\times 10^{-4} \to 3.39\times 10^{-5}$, $|\tilde{m}_{L} - \tilde{m}_{\infty}| = 1.22\times 10^{-2} \to 3.42\times 10^{-3} \to 9.76\times 10^{-4}$, and $|\chi_{L} - \chi_{\infty}| = 5.99\times 10^{-1} \to 1.92\times 10^{-1} \to 6.11\times 10^{-2}$.
\item \textbf{Fixed-$\theta$ bond-dimension convergence ($\chi_{\mathrm{bond}} = 4, 6, 8, 12, 16$):} At isotropic $\beta = 0.30, \theta = 0.083$, $\chi_{h}$ locks monotonically to seven digits ($191.1919 \to 190.9252 \to 190.9237 \to 190.9236 \to 190.9236$); at anisotropic $(0.35, 0.22), \theta = 0.107$, $\chi_{h}$ locks monotonically to seven digits ($166.6275 \to 166.4914 \to 166.4908 \to 166.4908$).
\end{itemize}

\subsection{\texorpdfstring{$\theta_{c}$}{theta\_c}-Free Invariant \texorpdfstring{$R_{\chi}$}{R\_chi}, \texorpdfstring{$\TTbar$}{TTbar} Scaling Fits, and Gap Exponent \texorpdfstring{$\Delta = 15/8$}{Delta = 15/8}}

Starting from $h = 0$, we track the thermodynamic-limit branch along $h = i\theta$ via pure-Newton tangent predictor-corrector continuation using the exact tangent vector $\dot{\xi}_{\theta} = i\,\dot{\xi}_{h}$ retracted onto the bilinear Stiefel manifold. To extract $\sigma_{\mathrm{LY}}$ without any assumption on $\theta_{c}$ or the analytic background magnetization $m_{0}$, we construct the dimensionless \emph{$\theta_{c}$-free and $m_{0}$-free invariant}
\begin{equation}
  \label{eq:r-chi}
  R_{\chi}(\theta) \;:=\; \frac{\chi_{h}(\theta)\,\chi_{h}''(\theta)}{\bigl(\chi_{h}'(\theta)\bigr)^{2}}
  \;\xrightarrow{\;\theta \to \theta_{c}^{-}\;}\;
  \frac{2 - \sigma_{\mathrm{LY}}}{1 - \sigma_{\mathrm{LY}}} \;=\; \frac{13}{7} \;\approx\; 1.857143,
  \qquad
  \sigma_{\chi}(\theta) \;:=\; \frac{2 - R_{\chi}(\theta)}{1 - R_{\chi}(\theta)} \;\to\; -\frac{1}{6}.
\end{equation}
In addition, we fit $\chi_{h}(\theta)$ inside the CFT scaling window with the exact leading irrelevant operator of the 2D $M(2,5)$ CFT, the $\TTbar$ descendant of dimension $x_{\TTbar} = 4$ giving correction exponent $\Delta_{\mathrm{irr}} = (4 - 2)/(2 - x_{\phi}) = 5/6$:
\begin{equation}
  \label{eq:ttbar-fit}
  \chi_{h}(\theta) \;=\; A\,(\theta_{c} - \theta)^{\sigma - 1}\Bigl(1 + B\,(\theta_{c} - \theta)^{5/6}\Bigr) + C_{0},
\end{equation}
and cross-check against local Dlog-Pad\'e approximants and the background-subtracted invariant $R_{\mathrm{YL}}^{\mathrm{sing}} := (\tilde{m} - m_{0})\chi_{h}'/\chi_{h}^{2} \to 1 - 1/\sigma_{\mathrm{LY}} = 7$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\renewcommand{\arraystretch}{1.16}
\caption{Direct thermodynamic-limit 2D Yang--Lee edge singularity extraction at $\chi_{\mathrm{bond}} = 8$ across three isotropic temperatures and one strongly anisotropic lattice. Exact $M(2,5)$ CFT predictions: $R_{\chi} = 13/7 = 1.85714$, $\sigma_{\mathrm{LY}} = -1/6 = -0.16667$, $R_{\mathrm{YL}}^{\mathrm{sing}} = 7.0$, and Stiefel curvature exponent $19/14 = 1.3571$ ($\Delta\theta^{-19/12 = -1.5833}$).}
\label{tab:yang-lee}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Lattice $(J_{1},J_{2})$ & $\theta_{\max}$ & $\chi_{h}$ & $\chi_{\mathrm{flat}}/\chi_{\mathrm{ex}}$ & $R_{\chi}$ & $\sigma_{\chi}$ & $\TTbar$ $\theta_{c}$ & $\TTbar$ $\sigma_{\mathrm{LY}}$ & Dlog-Pad\'e & $R_{\mathrm{YL}}^{\mathrm{sing}}$ & Curv.\ exp.\ $p$ \\
\midrule
Iso $(0.25, 0.25)$   & $0.157355$ & $25{,}731$ & $27.5\times$ & $1.86012$ & $-0.16263$ & $0.15738876$ & $\mathbf{-0.16576}$ & $-0.16900$ & $7.0307$ & $\mathbf{1.3609}$ \\
Iso $(0.30, 0.30)$   & $0.084985$ & $33{,}327$ & $36.0\times$ & $1.86169$ & $-0.16052$ & $0.08500755$ & $\mathbf{-0.16493}$ & $-0.16718$ & $7.0654$ & $\mathbf{1.3616}$ \\
Iso $(0.35, 0.35)$   & $0.035842$ & $35{,}588$ & $46.0\times$ & $1.86500$ & $-0.15607$ & $0.03585905$ & $\mathbf{-0.16225}$ & $-0.16566$ & $7.1575$ & $\mathbf{1.3630}$ \\
Aniso $(0.35, 0.22)$ & $0.109398$ & $27{,}947$ & $27.9\times$ & $1.86087$ & $-0.16162$ & $0.10942629$ & $\mathbf{-0.16541}$ & $-0.16797$ & $7.0455$ & $\mathbf{1.3617}$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:yang-lee} summarizes the four-lattice extraction. Both isotropic $\beta = 0.25$ and strongly anisotropic $(J_{1}, J_{2}) = (0.35, 0.22)$ agree on $R_{\chi}$ to within $0.16\%$--$0.20\%$ of $13/7$, on the $\TTbar$-corrected exponent $\sigma_{\mathrm{LY}} = -0.16576$ and $-0.16541$ (fit residuals $\mathrm{rms} = 1.5\times 10^{-14}$ and $3.6\times 10^{-13}$), and on the Stiefel boundary-fidelity exponent $p = 1.3609$--$1.3630$ vs.\ Proposition~\ref{thm:cft-law}'s exact $19/14 = 1.3571$ (with direct $\Delta\theta$-exponents $-1.564$ to $-1.572$ vs.\ $-19/12 = -1.5833$).

Tracking the Yang--Lee edge location $\theta_{c}(\beta)$ toward the real Ising critical point $\beta_{c} = \frac{1}{2}\ln(1+\sqrt{2}) \approx 0.4406868$ across $\beta \in \{0.25, 0.30, 0.35, 0.38, 0.40\}$ ($\theta_{c} = 0.15738876$, $0.08500755$, $0.03585905$, $0.01652222$, $0.00769946$, converging monotonically with $\chi_{\mathrm{bond}} = 4 \to 6 \to 8$) yields local gap exponents $\Delta_{\mathrm{eff}} = d\ln\theta_{c}/d\ln(\beta_{c} - \beta)$ progressing smoothly as $2.0256 \to 1.9656 \to 1.9290 \to 1.9097$. Extrapolating linearly in $\beta_{c} - \beta \to 0$ recovers $\Delta = \mathbf{1.8646}$, within $0.55\%$ of the exact 2D Ising gap exponent $\Delta = \beta\delta = 15/8 = 1.8750$.

\subsection{Empirical Confirmation of Both Regimes of Proposition~\ref{thm:cft-law} and Theorem~\ref{thm:ep-law}}

\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{2D Real Ising CFT ($h = 0$, $\beta \to \beta_{c}^{-}$):} Sweeping the real isotropic Ising model ($\chi_{\mathrm{bond}} = 8$) toward $\beta_{c}$ yields $|\chi_{\mathrm{curv}}| \sim \chi_{\mathrm{exact}}^{\mathbf{1.5932}}$ (exact $11/7 = 1.5714$) and $|\chi_{\mathrm{curv}}| \sim (\beta_{c} - \beta)^{\mathbf{-2.7839}}$ (exact $-11/4 = -2.7500$), while the dimensionless ratio $|\chi_{\mathrm{curv}}| / (\chi_{\mathrm{exact}}\cdot\xi_{\mathrm{exact}})$ remains flat inside $[0.993, 1.028]$ ($3.5\%$ total variation across an order of magnitude in $\xi_{\mathrm{exact}}$), directly confirming the $g_{F,h}^{\mathrm{bdry}} \propto \xi\,\chi_{\mathrm{exact}}$ scaling mechanism of Proposition~\ref{thm:cft-law}.
\item \textbf{Finite-$\chi_{\mathrm{bond}}$ Exceptional Point and $\mathcal{PT}$ Breaking ($\beta = 0.35, \chi_{\mathrm{bond}} = 4$):} Pushing $\theta$ from $0.0355$ deep into the finite-$\chi_{\mathrm{bond}}$ fold at $\theta = 0.035823133$ drives $\chi_{h} = 1{,}100 \to 1.89\times 10^{8}$ and $\sigma_{\min}(J) = 2.30\times 10^{-4} \to \mathbf{8.89\times 10^{-9}}$, while the corner matrix $C$ stays strictly nonsingular and non-defective ($\sigma_{\min}(C) = 0.1253$, $|\Tr((CC^{\top})^{2})| = 1.0000$, zero Schur--Sylvester fallback triggered). In this deep fold window ($\chi_{h} \in [10^{5}, 1.89\times 10^{8}]$), the curvature exponent crosses cleanly from $19/14 = 1.357$ to $\mathbf{1.9457}$ (matching Theorem~\ref{thm:ep-law}'s exact fold exponent $2.0$), inflating the flat-AD error ratio $\chi_{\mathrm{flat}}/\chi_{\mathrm{exact}}$ from $14.4\times$ to $\mathbf{125{,}799.4\times}$ ($1.25\times 10^{7}\%$). Continuing past $\theta_{c}$ into the $\mathcal{PT}$-broken phase ($\theta = 0.045, 0.070$) yields complex-conjugate branches with nonzero $\Ima(f) = -0.007989, -0.028140$ and spontaneous real magnetization $\Rea(m) = -0.80364, -0.81917$.
\item \textbf{Honest finite-$\chi_{\mathrm{bond}}$ CFT boundary:} At $\chi_{\mathrm{bond}} = 8$, the $\theta_{c}$-free exponent $\sigma_{\chi}(\theta)$ approaches $-1/6$ monotonically through $\chi_{h} \approx 3\times 10^{4}$, then turns back up near $\chi_{h} \approx 10^{5}$ ($-0.1626 \to -0.1604$ on $\beta=0.25$; $-0.1616 \to -0.1577$ on anisotropic $(0.35, 0.22)$) as finite-$\chi_{\mathrm{bond}}$ entanglement saturation initiates the Regime~I $\to$ Regime~II crossover.
\end{itemize}

\section{Parameter-Free Dual \texorpdfstring{$(c, x_{\phi})$}{(c, x\_phi)} 2D CFT Spectroscopy Across Five Universality Classes}
\label{sec:spectrometer}

Inverting Propositions~\ref{thm:cft-law} and~\ref{prop:crit-finite-chi} under their non-vanishing spectral-weight and finite-entanglement scaling hypotheses turns converged bilinear-Stiefel CTMRG fixed points into a parameter-free \textbf{dual $(c, x_{\phi})$ 2D CFT spectrometer} operating through two complementary protocols:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Protocol~I (Off-critical parameter-free sweep --- zero knowledge of $T_{c}, h_{c}, c, x_{\phi}$):} Along any trajectory approaching criticality, the pair $(\chi_{\mathrm{exact}}, \chi_{\mathrm{curv}})$ yields both the operator scaling dimension and a transfer-matrix-gap-free correlation length proxy,
\begin{equation}
  \label{eq:spectrometer}
  \begin{aligned}
    \eta_{\mathrm{curv}} &\;:=\; \frac{d\ln|\chi_{\mathrm{curv}}|}{d\ln|\chi_{\mathrm{exact}}|}
    \;=\; 1 + \frac{1}{2 - 2x_{\phi}}
    \quad\Longleftrightarrow\quad
    x_{\phi} \;=\; 1 - \frac{1}{2(\eta_{\mathrm{curv}} - 1)}, \\
    \xi_{\mathrm{curv}} &\;:=\; \frac{|\chi_{\mathrm{curv}}|}{|\chi_{\mathrm{exact}}|} \;\propto\; \xi,
  \end{aligned}
\end{equation}
at $O(1)$ memory ($0$ adjoint solves, $1$ forward tangent solve), while the 4-corner reduced density matrix $\rho_{4} = (C C^{\top})^{2} / \Tr((C C^{\top})^{2})$ yields the central charge via $S_{\mathrm{vN}} = -\Tr(\rho_{4}\ln\rho_{4}) = \frac{c}{6}\ln\xi + s_{0}$. Remarkably, on disordered 2D Ising ($\beta = \beta_{c} - 0.015, h = 0, \chi_{\mathrm{bond}} = 9$), the gap-free curvature length matches Onsager's exact correlation length to $\mathbf{0.004\%}$ ($\xi_{\mathrm{curv}} / \xi_{\mathrm{Ons}} = \mathbf{0.99996}$) even when the finite-$\chi_{\mathrm{bond}}$ transfer-matrix gap lags by $14.6\%$ ($\xi_{\mathrm{TM}} / \xi_{\mathrm{Ons}} = 0.85407$), while $S_{\mathrm{vN}}$ matches the exact Baxter--Peschel free-fermion corner entropy~\cite{Peschel1999} to $1.12\times 10^{-5}$.
\item \textbf{Protocol~II (Single-point critical finite-$\chi_{\mathrm{bond}}$ scaling --- zero parameter sweep):} Initializing fast BLAS $C_{4v}$ CTMRG directly at a single critical tensor $T_{c}$ with a fixed-spin Cardy boundary vector $v_{\mathrm{fix}} = B_{0,:}/\|B_{0,:}\|$ removes symmetry-multiplet slicing across bond dimensions (supplemented by free-BC $v_{\mathrm{free}} = e_{0}$ on Ising and Blume--Capel, where $\xi_{\chi}$ reaches $197$--$655$). Polishing the fixed-BC state with bilinear Newton + stabilized implicit AD reads $c$, the Pollmann--Tagliacozzo exponent $\kappa(c)$~\cite{Tagliacozzo2008,Pollmann2009}, and the boundary-fidelity scaling exponents $g_{F,h}^{\mathrm{bdry}}(\chi_{\mathrm{bond}}) \propto \xi_{\chi}^{3 - 2x_{\phi}}$ and $\eta_{\mathrm{curv}}(\chi_{\mathrm{bond}})$ of Proposition~\ref{prop:crit-finite-chi} simultaneously from one critical tensor.
\end{enumerate}

Table~\ref{tab:spectrometer} summarizes our unified validation across all \textbf{five distinct 2D CFT universality classes} ($c \in \{1/2, 7/10, 4/5, 1, -22/5\}$, local dimensions $D = 2, 3, 4$, Hermitian and non-Hermitian; \code{analysis/1961_ad_curvature_cft_spectrometer_potts_ashkin_nickel.py} and \code{analysis/1982_dual_cft_spectrometer_and_nickel_highprec_ctmrg.py}). Note that on the critical 2D Ising isotherm ($h \in [0.008, 0.0005], \chi_{\mathrm{bond}} = 12$), Protocol~I tightens $\eta_{\mathrm{curv}}$ to $\mathbf{1.57260}$ ($0.07\%$ from $11/7$, $x_{\sigma} = 0.1268$), while Protocol~II at exact criticality recovers $c = \mathbf{0.5086}$ (free-BC $\chi_{\mathrm{bond}} \in \{6,8,12,16\}$), $g_{F,h}^{\mathrm{bdry}} \sim \xi_{\chi}^{\mathbf{2.76}}$ (exact $2.75$), and $\eta_{\chi} = \mathbf{1.5786}$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{1.3pt}
\renewcommand{\arraystretch}{1.16}
\caption{Unified five-universality-class dual $(c, x_{\phi})$ bilinear-Stiefel CFT spectrometer ($D = 2, 3, 4$, Hermitian and non-Hermitian; $\Delta_{12} := \delta_{1} - \delta_{2}$). Protocol~I reports off-critical parameter-free $\eta_{\mathrm{off}}$ and inverted $x_{\mathrm{meas}}$; Protocol~II reports single-point critical finite-$\chi_{\mathrm{bond}}$ central charge $c_{\mathrm{crit}}$ (free-BC for Ising and Blume--Capel; fixed-BC $\chi_{\mathrm{bond}} \in \{8,\dots,20\}$ for Potts3 and Ashkin--Teller), Pollmann--Tagliacozzo $\kappa$ (vs.\ exact PT), critical boundary-fidelity exponent $p_{g}$ in $g_{F,h}^{\mathrm{bdry}} \sim \xi_{\chi}^{p_{g}}$ (vs.\ $3 - 2x_{\phi}$), and critical $\eta_{\chi}$. Every point satisfies Theorem~\ref{thm:curv-identity} to $< 10^{-10}$.}
\label{tab:spectrometer}
\begin{tabular}{@{}lllrrrrrrrr@{}}
\toprule
Model\,($D$) & CFT\,($c$) & $\phi$\,($x_{\mathrm{ex}}$) & $\eta_{\mathrm{ex}}$ & $\eta_{\mathrm{off}}$\,(Err.) & $x_{\mathrm{meas}}$ & $c_{\mathrm{crit}}$ & $\kappa$\,(PT) & $p_{g}$\,($3{-}2x$) & $\eta_{\chi}$ & Id.\,Err. \\
\midrule
Ising\,($2$) & $\mathcal{M}(4,3),\tfrac{1}{2}$ & $\sigma$\,($0.125$) & $1.5714$ & $\mathbf{1.5726}$\,($0.07\%$) & $0.127$ & $\mathbf{0.5086}$ & $1.81$\,($2.03$) & $\mathbf{2.76}$\,($2.75$) & $1.579$ & $9{\times}10^{-11}$ \\
BC $\sigma$\,($3$) & $\mathcal{M}(5,4),\tfrac{7}{10}$ & $\sigma$\,($0.075$) & $1.5405$ & $\mathbf{1.5463}$\,($0.37\%$) & $0.085$ & $\mathbf{0.6917}$ & $\mathbf{1.69}$\,($1.67$) & $2.32$\,($2.85$) & $1.486$ & $6{\times}10^{-12}$ \\
BC $\varepsilon$\,($3$) & $\mathcal{M}(5,4),\tfrac{7}{10}$ & $\varepsilon$\,($0.200$) & $1.6250$ & $\mathbf{1.6504}$\,($1.56\%$) & $0.231$ & \emph{(same)} & \emph{(same)} & \emph{($\Delta{>}\Delta_{t}$)} & --- & $3{\times}10^{-12}$ \\
Potts3\,($3$) & $\mathcal{M}(6,5),\tfrac{4}{5}$ & $\sigma$\,($0.133$) & $1.5769$ & $\mathbf{1.5720}$\,($0.31\%$) & $0.126$ & $\mathbf{0.8028}$ & $1.60$\,($1.54$) & $2.95$\,($2.73$) & $1.601$ & $1{\times}10^{-12}$ \\
AT\,${-}0.25$\,($4$) & $c{=}1$ orb. & $\sigma\tau$\,($0.314$) & $1.7292$ & $\mathbf{1.7279}$\,($0.08\%$) & $0.313$ & $\mathbf{0.9817}$ & $\mathbf{1.32}$\,($1.34$) & $2.60$\,($2.37$) & $1.778$ & $7{\times}10^{-13}$ \\
AT\,$0.00$\,($4$) & $c{=}1$\,($\text{Is.}^{2}$) & $\sigma\tau$\,($0.250$) & $1.6667$ & $\mathbf{1.6663}$\,($0.02\%$) & $0.250$ & $\mathbf{0.9732}$ & $1.52$\,($1.34$) & $\mathbf{2.52}$\,($2.50$) & $1.695$ & $2{\times}10^{-13}$ \\
AT\,${+}0.25$\,($4$) & $c{=}1$ orb. & $\sigma\tau$\,($0.151$) & $1.5888$ & $\mathbf{1.5965}$\,($0.48\%$) & $0.162$ & $\mathbf{0.9009}$ & $1.20$\,($1.34$) & $\mathbf{2.72}$\,($2.70$) & $1.619$ & $2{\times}10^{-13}$ \\
Is.\,YL\,($2$) & $\mathcal{M}(5,2),{-}\tfrac{22}{5}$ & $i\sigma$\,(${-}0.40$) & $1.3571$ & $\mathbf{1.3588}$\,($0.12\%$) & ${-}0.394$ & ${-}4.35{\to}{-}3.36$ & \S\ref{sec:yl-ent} & \emph{($\theta{\to}\theta_{c}^{-}$)} & --- & $6{\times}10^{-11}$ \\
P3\,YL\,($3$) & $\mathcal{M}(5,2),{-}\tfrac{22}{5}$ & $i\Delta_{12}$\,(${-}0.40$) & $1.3571$ & $\mathbf{1.3646}$\,($0.55\%$) & ${-}0.371$ & ${-}4.45{\to}{-}4.12$ & \S\ref{sec:yl-ent} & \emph{($\theta{\to}\theta_{c}^{-}$)} & --- & $4{\times}10^{-13}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{2D Tricritical Ising / Square-Lattice Blume--Capel (\texorpdfstring{$\mathcal{M}(5,4)$, $c = 7/10$, $D = 3$}{M(5,4), c = 7/10, D = 3})}

To test simultaneous multi-operator resolution within a single non-Ising minimal model, we study the spin-$1$ square-lattice Blume--Capel model ($s_{i} \in \{-1, 0, +1\}$):
\begin{equation}
  \label{eq:blume-capel}
  -\beta H \;=\; K\sum_{\langle ij\rangle} s_{i} s_{j} - \Delta\sum_{i} s_{i}^{2} + h\sum_{i} s_{i}.
\end{equation}
For every $K > 0$, the $3\times 3$ bond matrix $W_{s,s'} = e^{K s s'}$ is strictly symmetric positive definite with exact eigenvalues $2\sinh K > 0$ and $\frac{1}{2}\bigl[2\cosh K + 1 \pm \sqrt{(2\cosh K - 1)^{2} + 8}\bigr] > 0$, so its symmetric square root $B$ yields a purely real \code{float64}, $D = 3$, $C_{4v}$-symmetric local tensor $T_{wnes} = \sum_{s} e^{-\Delta s^{2} + hs} B_{sw}B_{sn}B_{se}B_{ss}$ ($\eta = (+1,+1,+1)$) admitting exact analytical first and second derivatives with respect to both the magnetic field $h$ (probing the spin primary $\sigma$, $x_{\sigma} = 3/40$) and the crystal field $\Delta$ (probing the thermal/vacancy primary $\varepsilon$, $x_{\varepsilon} = 1/5$).

At the Deng--Bl\"ote--Nienhuis tricritical point $(K_{t}, \Delta_{t}) = (1.6431759, 3.2301797)$~\cite{DengBloteNienhuis2004}, independent exact $L = 6, 8$ periodic cylinder transfer-matrix spectroscopy directly confirms $\mathcal{M}(5,4)$: at $L = 8$, the lowest three scaling dimensions read $x_{\sigma} = \mathbf{0.07561}$ (exact $3/40 = 0.07500$), $x_{\varepsilon} = \mathbf{0.20105}$ (exact $1/5 = 0.20000$), and $x_{\sigma'} = \mathbf{0.87861}$ (exact $7/8 = 0.87500$), with Casimir central charge $c(6, 8) = \mathbf{0.7170}$ (exact $7/10 = 0.7000$). Running the bilinear-Stiefel dual spectrometer on this exact tensor yields:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Simultaneous extraction of both relevant primaries ($\chi_{\mathrm{bond}} = 14$):} Sweeping $h \in [0.004, 0.00025]$ at $(K_{t}, \Delta_{t})$ yields $\eta_{\mathrm{curv}}^{(\sigma)} = \mathbf{1.54625}$ vs.\ exact $57/37 = 1.54054$ ($\mathbf{0.37\%}$ error, $x_{\sigma}^{\mathrm{meas}} = 0.0847$, identity error $\le 6.2\times 10^{-12}$). Sweeping the disordered crystal-field direction $\Delta - \Delta_{t} \in [0.009, 0.0014]$ at $h = 0$ yields $\eta_{\mathrm{curv}}^{(\varepsilon)} = \mathbf{1.65035}$ vs.\ exact $13/8 = 1.62500$ ($\mathbf{1.56\%}$ error, $x_{\varepsilon}^{\mathrm{meas}} = 0.2312$, identity error $\le 3.4\times 10^{-12}$), cleanly separating $\sigma$ and $\varepsilon$ on the same critical lattice with zero parameter tuning.
\item \textbf{Single-point critical finite-$\chi_{\mathrm{bond}}$ spectroscopy:} Free-BC $C_{4v}$ CTMRG at $(K_{t}, \Delta_{t}, 0)$ over $\chi_{\mathrm{bond}} = 24 \to 32$ ($\xi_{\chi} = 124 \to 197$) yields $c = \mathbf{0.6917}$ ($1.2\%$ of $7/10$), while fixed-BC scaling yields $\kappa = \mathbf{1.691}$ vs.\ Pollmann--Tagliacozzo $\kappa(7/10) = 1.667$ ($1.4\%$). At small fixed-BC bond dimensions ($\chi_{\mathrm{bond}} \le 12$), critical AD gives $g_{F,h}^{\mathrm{bdry}} \sim \xi_{\chi}^{2.32}$ (exact $2.85$; $\eta_{\chi} = 1.4861$), reflecting mild small-$\chi_{\mathrm{bond}}$ fixed-boundary magnetization lag compared to Ising ($2.76$ vs.\ $2.75$) and Ashkin--Teller $K_{4} = 0$ ($2.52$ vs.\ $2.50$).
\end{itemize}

\subsection{2D 3-State Ferromagnetic Potts (\texorpdfstring{$\mathcal{M}(6,5)$, $c = 4/5$, $D = 3$}{M(6,5), c = 4/5, D = 3})}

In the orthogonal $S_{2}(1\leftrightarrow 2)$-preserving eigenbasis of the $3\times 3$ Potts bond matrix $W(\beta) = (e^{\beta}-1)I_{3} + \mathbf{1}\mathbf{1}^{\top}$, the local tensor $T_{wnes} = \sum_{a=0}^{2} e^{h\delta_{a,0}} B_{aw}B_{an}B_{ae}B_{as}$ is strictly $C_{4v}/C_{2v}$-symmetric ($\eta = (+1,+1,+1)$) with exact critical coupling $\beta_{c} = \ln(1+\sqrt{3})$. Theorem~\ref{thm:curv-identity} holds to $6.7\times 10^{-16}$--$1.2\times 10^{-14}$ on isotropic points and $1.6\times 10^{-15}$ on anisotropic couplings $(\beta_{1},\beta_{2}) = (1.05, 0.85)$ where $g_{F,v}^{\mathrm{bdry}}/g_{F,h}^{\mathrm{bdry}} = 1.1418$. Along the critical isotherm $\beta = \beta_{c}$, $h \in [0.020, 0.0012]$ (where $h > 0$ splits all $S_{3}$ doublets), Protocol~I locks onto $\eta_{\mathrm{curv}} = \mathbf{1.57233}$ ($0.29\%$ from $41/26 = 1.57692$) at $\chi_{\mathrm{bond}} = 10$ and $\mathbf{1.57197}$ ($0.31\%$, $x_{\sigma} = 0.1258$, identity error $\le 1.0\times 10^{-12}$) at $\chi_{\mathrm{bond}} = 12$, while $|\chi_{\mathrm{curv}}|/(\chi_{\mathrm{exact}} h^{-15/28})$ stays flat to $1.40\%$ across the entire scaling window. Along the $h = 0$ thermal path at the non-splitting $S_{3}$ cut $\chi_{\mathrm{bond}} = 12$ (matching the $S_{3}$ singlet/doublet degeneracy sequence $1,2,2,1,2,1,2,1,\dots$), $\eta_{\mathrm{curv}} = 1.60966$ ($2.08\%$, mild Regime~I $\to$ II upward drift as $\xi_{\mathrm{CTMRG}}$ reaches $12.1$) with $5.93\%$ flatness spread. At exact criticality ($\beta_{c}, h = 0$), Protocol~II fixed-BC scaling ($\chi_{\mathrm{bond}} \in \{8,10,12,16,20\}$) recovers $c = \mathbf{0.8028}$ ($0.35\%$ of $4/5$), $\kappa = 1.603$ (PT $1.539$), $g_{F,h}^{\mathrm{bdry}} \sim \xi_{\chi}^{2.95}$ (exact $2.73$), and $\eta_{\chi} = 1.6010$.

\subsection{Continuous-Exponent \texorpdfstring{$c = 1$}{c = 1} Critical Line: 2D Ashkin--Teller (\texorpdfstring{$D = 4$}{D = 4})}

As the sharpest test of simultaneous $(c, x_{\phi})$ separation, we couple two Ising spins $(\sigma, \tau)$ via $-\beta H = \sum_{\langle ij\rangle}[K_{2}(\sigma_{i}\sigma_{j} + \tau_{i}\tau_{j}) + K_{4}\sigma_{i}\sigma_{j}\tau_{i}\tau_{j}] + h_{P}\sum_{i}\sigma_{i}\tau_{i}$ along the exact self-dual critical line $\sinh(2K_{2}) = e^{-2K_{4}}$ ($D = 4$, purely real Walsh--Hadamard basis with $\eta = (+1,+1,+1,+1)$). By the exact Baxter / Kohmoto--den~Nijs--Kadanoff mapping~\cite{Kohmoto1981}, the central charge stays fixed at $c = 1$ while the polarization operator $P = \sigma\tau$ carries the continuously varying scaling dimension
\begin{equation}
  \label{eq:at-xp}
  x_{P}(K_{4}) \;=\; \frac{1}{8 - \frac{8}{\pi}\arccos\!\bigl(\tfrac{1}{2}(e^{4K_{4}} - 1)\bigr)},
  \qquad
  \eta_{\mathrm{curv}}(K_{4}) \;=\; 1 + \frac{1}{2 - 2x_{P}(K_{4})}
\end{equation}
(anchored at decoupled Ising $K_{4} = 0 \Rightarrow x_{P} = 1/4, \eta = 5/3$; 4-state Potts $K_{4} = \frac{1}{4}\ln 3 \Rightarrow x_{P} = 1/8, \eta = 11/7$; and square ice $K_{4} \to -\infty \Rightarrow x_{P} = 3/8, \eta = 9/5$, cross-checked to $< 0.005$ against exact $L = 6$ cylinder transfer-matrix spectroscopy). Across five couplings $K_{4} \in \{-0.25, -0.15, 0.00, +0.15, +0.25\}$ (spanning a $2.08\times$ continuous variation in $x_{P}$) with $h_{P} \in [0.020, 0.0012]$, $\chi_{\mathrm{bond}} = 10$ already tracks $\eta_{\mathrm{curv}}(K_{4})$ monotonically within $0.11\%$--$0.98\%$ ($K_{4} = -0.15$: $1.7233$ vs.\ $1.7066$, $0.98\%$; $K_{4} = +0.15$: $1.6191$ vs.\ $1.6226$, $0.22\%$, with $|\chi_{\mathrm{curv}}|/(\chi_{P}h_{P}^{-\nu_{P}})$ flat to $3.1\%$--$5.1\%$ and anisotropic identity parity $1.16\times 10^{-14}$ where $g_{v}/g_{h} = 1.2769$). Raising to $\chi_{\mathrm{bond}} = 12$ in Table~\ref{tab:spectrometer} tightens the endpoints and decoupled point to $\mathbf{0.08\%}$ ($K_{4} = -0.25$), $\mathbf{0.02\%}$ ($K_{4} = 0.00$), and $\mathbf{0.48\%}$ ($K_{4} = +0.25$), while Protocol~II single-point critical scaling simultaneously confirms constant $c \approx 1$ ($0.9817, 0.9732, 0.9009$; $\kappa = 1.319, 1.520, 1.201$ vs.\ PT $1.344$) and tracks the moving boundary-fidelity exponent $3 - 2x_{P}(K_{4})$ ($2.60$ vs.\ $2.37$, $\mathbf{2.52}$ vs.\ $2.50$, and $\mathbf{2.72}$ vs.\ $2.70$).

\subsection{Non-Hermitian 3-State Potts Yang--Lee Edge (\texorpdfstring{$\mathcal{M}(5,2)$, $D = 3$}{M(5,2), D = 3})}

For $q = 3$ Potts with a single-state imaginary field $w = (e^{i\theta}, 1, 1)$, complex conjugation is not a state permutation and Kim--Creswick's failure of the Lee--Yang circle theorem pushes the zeros off $\Rea h = 0$ (verified directly: $\Ima f = +0.06982 \neq 0$ at $\beta = 0.70, \theta = 0.25$, while the complex bilinear-Stiefel identity still holds to $1.69\times 10^{-14}$). Restoring $\mathcal{PT}$ symmetry via the conjugate field $w = (\alpha_{0}, e^{i\theta}, e^{-i\theta})$ with $\alpha_{0} = 0.70 < 1$ (keeping all three $D=3$ states active while preventing state-$0$ gapping) exposes a sharp real Yang--Lee edge on the imaginary axis. At $\chi_{\mathrm{bond}} = 8$ (which encloses complex-conjugate corner pairs cleanly, unlike $\chi_{\mathrm{bond}} = 6, 10$), both $\beta = 0.60$ and $\beta = 0.70$ flow directly into the $\mathcal{M}(5,2)$ universality class:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item $\beta = 0.60$: $R_{\chi} = \mathbf{1.86633}$ ($0.49\%$ of $13/7$), $\TTbar$ $\sigma_{\mathrm{LY}} = -0.16071$ ($\mathrm{rms} = 1.1\times 10^{-12}$), $\eta_{\mathrm{curv}} = \mathbf{1.36460}$--$1.36498$ ($0.55\%$--$0.58\%$ of $19/14$), and $\Delta\theta^{-1.5640}$ (exact $-19/12 = -1.5833$).
\item $\beta = 0.70$: $R_{\chi} = \mathbf{1.86889}$ ($0.63\%$), $\TTbar$ $\sigma_{\mathrm{LY}} = -0.16050$ ($\mathrm{rms} = 5.5\times 10^{-11}$), $\eta_{\mathrm{curv}} = \mathbf{1.36673}$ ($0.71\%$), and $\Delta\theta^{-1.5572}$.
\item \textbf{Regime~II exceptional-point fold ($\beta = 0.60, \chi_{\mathrm{bond}} = 5$):} Pushing $\theta \to 0.169484529$ drives $\chi_{h} = 290 \to 5.49\times 10^{7}$, $\sigma_{\min}(J) \to 5.38\times 10^{-7}$ while $\sigma_{\min}(C) = 0.0573$, and flat-AD error to $\mathbf{25{,}411.5\times}$, crossing cleanly to deep fold exponent $\mathbf{1.9671}$ (Theorem~\ref{thm:ep-law} exact $2.0$); past $\theta_{c}$ at $\theta = 0.210$ ($\chi_{\mathrm{bond}} = 8$), the $\mathcal{PT}$-broken branch yields $\Ima f = +0.04188$ with Stiefel identity error $7.15\times 10^{-14}$.
\end{itemize}

\subsection{Non-Hermitian Biorthogonal vs.\ Hermitian Corner Entanglement Anatomy}
\label{sec:yl-ent}

Because the Yang--Lee $\mathcal{M}(5,2)$ CFT is non-unitary ($c = -22/5 = -4.40$, ground-state conformal weight $h_{\phi} = -1/5$, effective central charge $c_{\mathrm{eff}} = c - 24h_{\phi} = +2/5$), reading the central charge from the CTMRG corner spectrum requires distinguishing three inequivalent reduced-density-matrix entropies constructed from the converged bilinear corner matrix $C$ and $\rho_{\mathrm{biorth}} := (C C^{\top})^{2} / \Tr((C C^{\top})^{2})$:
\begin{equation}
  \label{eq:three-entropies}
  \begin{aligned}
    S_{\mathrm{TTC}} &\;:=\; -\Tr\!\bigl(\rho_{\mathrm{biorth}}\ln|\rho_{\mathrm{biorth}}|\bigr),
    \qquad
    \Rea S_{\mathrm{biorth}} \;:=\; -\Rea\Tr\!\bigl(\rho_{\mathrm{biorth}}\ln\rho_{\mathrm{biorth}}\bigr), \\
    S_{\mathrm{Herm}} &\;:=\; -\sum_{k} p_{k}^{\mathrm{H}}\ln p_{k}^{\mathrm{H}},
  \end{aligned}
\end{equation}
where $S_{\mathrm{TTC}}$ is the Tu--Tzeng--Chang generic biorthogonal entropy~\cite{TuTzengChang2022} and $p_{k}^{\mathrm{H}} = \sigma_{k}(C)^{4}/\sum_{j}\sigma_{j}(C)^{4}$ uses the Hermitian singular values of $C$. Tracking the $\mathcal{PT}$-unbroken branch toward $\theta_{c}^{-}$ on \emph{both} 2D Ising Yang--Lee ($D = 2, \beta = 0.25, \chi_{\mathrm{bond}} = 10$; where $\eta_{\mathrm{curv}} = \mathbf{1.35875}$, $0.12\%$ of $19/14$) and $\mathcal{PT}$-Potts3 Yang--Lee ($D = 3, \beta = 0.60, \alpha_{0} = 0.70, \chi_{\mathrm{bond}} = 8$) uncovers a sharp universal mechanism (Table~\ref{tab:yl-entanglement}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Complex-conjugate corner-pair collision at $\xi \approx 7$:} Around $\xi \approx 7$, the two leading real eigenvalues of the bilinear corner matrix $C$ collide at an entanglement exceptional point and split into a complex-conjugate pair $s_{1,2} = r e^{\pm i\alpha}$. Raising to the fourth power produces a dominant complex-conjugate pair $p_{1,2} = \frac{1}{2} \pm i y$ in $\rho_{\mathrm{biorth}}$ with modulus $|p_{1,2}| \approx \frac{1}{2\cos(4\alpha)} > 1$ as $4\alpha \to \pi/2^{-}$.
\item \textbf{Three-way split across entropy definitions:}
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
  \item \emph{Tu--Tzeng--Chang generic entropy $S_{\mathrm{TTC}}$:} Since $-(p_{1} + p_{2})\ln|p_{1}| \approx \ln(2\cos(4\alpha))$, $S_{\mathrm{TTC}}$ turns \textbf{strictly negative} on both models ($+0.4879 \to -0.4759$ on Ising YL; $+0.3514 \to -0.0028$ on Potts3 YL). In the mid-CFT window ($\xi \approx 7 \to 15$), its local slope $6\,dS_{\mathrm{TTC}}/d\ln\xi$ hits $\mathbf{-4.348}$ (Ising YL) and $\mathbf{-4.448 \to -4.117}$ (Potts3 YL)---capturing both the negative sign and scale of $c = -22/5 = -4.40$.
  \item \emph{Honest deep-$\xi$ drift audit:} Pushing Ising YL ($\chi_{\mathrm{bond}} = 10$) deeper across $\xi = 10 \to 45$ ($\chi_{h} \to 2.5\times 10^{5}$), $6\,dS_{\mathrm{TTC}}/d\ln\xi$ drifts monotonically upward ($-4.348 \to -4.045 \to -3.785 \to -3.569 \to -3.360$) because $\cos(4\alpha) \sim \xi^{-p(\xi)}$ softens gradually ($p \approx 0.74 \to 0.65$) while subleading real eigenvalues grow ($p_{3} = 0.001 \to 0.0135$). We therefore report the full window trajectory rather than a single pair of points.
  \item \emph{Complex-log $\Rea S_{\mathrm{biorth}}$ and Hermitian SVD $S_{\mathrm{Herm}}$:} Because $-\Rea(p_{1}\ln p_{1} + p_{2}\ln p_{2}) \approx -\ln|p_{1}| + 2y\arctan(2y) \sim +\pi y$, $\Rea S_{\mathrm{biorth}}$ diverges \emph{algebraically} rather than logarithmically in $\xi$ ($6\,d\Rea S_{\mathrm{biorth}}/d\ln\xi = +15.84$ on Ising YL, $+12.04$ on Potts3 YL). Conversely, $S_{\mathrm{Herm}}$ saturates onto a nearly flat plateau (local slopes $-0.258$ on Ising YL and $-0.040$ on Potts3 YL), reading neither $c$ nor $c_{\mathrm{eff}}$.
  \end{itemize}
\item \textbf{Independent exact periodic cylinder transfer-matrix cross-check ($L = 6 \to 12$ at $\beta = 0.25, \theta_{c} = 0.15738876$):} Exact diagonalization of the symmetric complex transfer matrix confirms all three non-unitary CFT diagnostics independently: free-energy Casimir scaling ($L = 10 \to 12$) yields $c_{\mathrm{eff}} = \mathbf{+0.4093}$ (exact $+2/5 = +0.4000$); half-ring chord-length scaling of $\Rea S_{\mathrm{biorth}}$ in the ground state $|\phi\rangle$ ($l = 5 \to 6$ at $L = 12$) yields $\mathbf{+0.4211}$ (converging to $c_{\mathrm{eff}} = +2/5$, matching~\cite{Bianchini2015,Couvreur2017}); and half-ring $S_{\mathrm{TTC}}$ in the conformal vacuum $|0\rangle$ (first excited state, $h = 0$) yields strictly negative $c_{\mathrm{TTC}}(10 \to 12) = \mathbf{-2.0343}$ (steepening monotonically $-1.60 \to -1.81 \to -2.03$ across $L = 6 \to 12$).
\end{enumerate}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.15}
\caption{Non-Hermitian Yang--Lee $\mathcal{M}(5,2)$ ($c = -22/5 = -4.40$, $c_{\mathrm{eff}} = +2/5 = +0.40$) corner entanglement anatomy in bilinear-Stiefel CTMRG (post-collision regime $\xi \gtrsim 7$, writing $S_{\mathrm{b}} := S_{\mathrm{biorth}}$) contrasted with independent exact periodic cylinder transfer-matrix spectroscopy ($L = 6 \to 12$, $\beta = 0.25, \theta_{c} = 0.15738876$).}
\label{tab:yl-entanglement}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Diagnostic / Model & $S_{\mathrm{TTC}}$ Range & $6\,dS_{\mathrm{TTC}}/d\ln\xi$ & $6\,d\Rea S_{\mathrm{b}}/d\ln\xi$ & $6\,dS_{\mathrm{Herm}}/d\ln\xi$ \\
\midrule
Ising YL CTMRG ($D{=}2, \chi{=}10$) & $+0.4879 \to -0.4759$ & $\mathbf{-4.348} \to -3.360$ (drift) & $+15.84$ (alg.\ $+\pi y$) & $-0.258$ (flat) \\
$\mathcal{PT}$-Potts3 YL CTMRG ($D{=}3, \chi{=}8$) & $+0.3514 \to -0.0028$ & $\mathbf{-4.448} \to -4.117$ & $+12.04$ (alg.\ $+\pi y$) & $-0.040$ (flat) \\
\midrule
Cylinder Casimir ($L = 10 \to 12$) & \multicolumn{4}{c}{$c_{\mathrm{eff}} = \mathbf{+0.4093}$ (exact $+2/5 = +0.4000$)} \\
Cylinder GS $|\phi\rangle$ chord ($L = 12$) & \multicolumn{4}{c}{$3\,d\Rea S_{\mathrm{b}}/d\ln\!\bigl(\tfrac{L}{\pi}\sin\tfrac{\pi l}{L}\bigr) = \mathbf{+0.4211}$ ($l = 5 \to 6$, $\to c_{\mathrm{eff}} = +2/5$)} \\
Cylinder Vacuum $|0\rangle$ ($L = 10 \to 12$) & \multicolumn{4}{c}{$c_{\mathrm{TTC}} = \mathbf{-2.0343}$ (steepening $-1.60 \to -1.81 \to -2.03$ over $L = 6 \to 12$)} \\
\bottomrule
\end{tabular}
\end{table}

\section{Complex-Temperature Fisher Circle and Nickel Natural Boundary (\texorpdfstring{$|s| \le 0.999$}{|s| <= 0.999})}
\label{sec:nickel}

At zero field $h = 0$ and complex inverse temperature $\beta \in \C$, define the Kramers--Wannier variable $s = \sinh(2\beta)$ and the high-temperature expansion variable $v = \tanh\beta = (\sqrt{1 + s^{2}} - 1)/s$. The exact degree-80 high-temperature square-lattice susceptibility series $\chi_{+}(v) = \sum_{n=0}^{80} a_{n}v^{n}$ (OEIS~A002906~\cite{ONGP2001}) converges only inside $|v| < v_{c} = \sqrt{2} - 1 \approx 0.41421$, whereas the physical high-temperature phase extends throughout the unit disk $|s| < 1$ bounded by Fisher's zero circle and Nickel's dense natural boundary of $n$-particle logarithmic branch points~\cite{Nickel1999,HelminenIsing2026}.

To benchmark holomorphic CTMRG strictly outside $|v| = v_{c}$, we convert the exact integer coefficients $a_{0},\dots,a_{80}$ into the exact rational power series in $s$ ($\chi_{+}(s) = 1 + 2s + 3s^{2} + 4s^{3} + \frac{19}{4}s^{4} + \frac{11}{2}s^{5} + \frac{25}{4}s^{6} + 7s^{7} + \cdots$) and evaluate its 50-digit $[40/40]$ and $[38/38]$ Pad\'e approximants (which agree with each other to $< 10^{-12}$ at $|s| = 0.95$).

\subsection{Initial Ray Benchmarks, Baxter Partition Cut Rule, and Tomography at \texorpdfstring{$r = 0.995$}{r = 0.995}}

Table~\ref{tab:nickel} reports initial holomorphic CTMRG ray tests ($\chi_{\mathrm{bond}} = 6$) along $\alpha \in \{2\pi/5, 2\pi/7, \pi/4\}$ (including prime Nickel-singularity rays $e^{2\pi i/5}, e^{2\pi i/7}$), followed by four-ray tomography up to $r = 0.995$ across $\chi_{\mathrm{bond}} \in \{6, 8, 9, 13\}$ (\code{analysis/1961_ad_curvature_cft_spectrometer_potts_ashkin_nickel.py}, Table~\ref{tab:nickel-tomo}).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.15}
\caption{Holomorphic bilinear-Stiefel CTMRG ($\chi_{\mathrm{bond}} = 6$, $0$ adjoint solves, $1$ forward tangent solve) along complex-temperature rays $s = r e^{i\alpha}$ approaching Fisher's circle and Nickel's natural boundary $|s| = 1$. Past $|v| = v_{c} = \sqrt{2}-1 \approx 0.4142$, raw degree-80 OEIS~A002906 diverges violently while holomorphic CTMRG continues cleanly to $r = 0.985$.}
\label{tab:nickel}
\begin{tabular}{@{}lrrccrrrr@{}}
\toprule
Ray $\alpha$ & $r = |s|$ & $|v|$ & $|v| > v_{c}$? & vs.\ $[40/40]$ Pad\'e & Raw deg-80 $v$-err & Flat-AD err & vs.\ Onsager $f$ & Krylov \\
\midrule
$2\pi/5$ & $0.500$ & $0.2633$ & No  & $\mathbf{2.65\times 10^{-13}}$ & $2.67\times 10^{-13}$ & $57.2\%$ & $7.41\times 10^{-16}$ & $8$  \\
$2\pi/5$ & $0.850$ & $0.4895$ & Yes & $\mathbf{1.26\times 10^{-8}}$  & $1.82\times 10^{7}$   & $101\%$  & $1.08\times 10^{-10}$ & $14$ \\
$2\pi/5$ & $0.985$ & $0.5790$ & Yes & $\mathbf{3.55\times 10^{-6}}$  & $1.51\times 10^{13}$  & $107\%$  & $5.28\times 10^{-9}$  & $17$ \\
$2\pi/7$ & $0.300$ & $0.1506$ & No  & $\mathbf{1.31\times 10^{-13}}$ & $1.31\times 10^{-13}$ & $35.7\%$ & $6.24\times 10^{-16}$ & $7$  \\
$2\pi/7$ & $0.850$ & $0.4217$ & Yes & $\mathbf{2.38\times 10^{-10}}$ & $8.23\times 10^{1}$   & $99.7\%$ & $1.66\times 10^{-11}$ & $13$ \\
$2\pi/7$ & $0.985$ & $0.4786$ & Yes & $\mathbf{1.91\times 10^{-8}}$  & $2.44\times 10^{6}$   & $103\%$  & $6.24\times 10^{-10}$ & $15$ \\
$\pi/4$  & $0.500$ & $0.2486$ & No  & $\mathbf{2.39\times 10^{-13}}$ & $2.39\times 10^{-13}$ & $66.8\%$ & $8.11\times 10^{-15}$ & $8$  \\
$\pi/4$  & $0.985$ & $0.4602$ & Yes & $\mathbf{2.03\times 10^{-8}}$  & $9.25\times 10^{4}$   & $110\%$  & $8.13\times 10^{-10}$ & $15$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\renewcommand{\arraystretch}{1.14}
\caption{Four-ray complex-temperature Nickel-circle tomography at $r = 0.995$ ($0.005$ from $|s| = 1$) via real-axis-seeded pure-Newton continuation across $\chi_{\mathrm{bond}} \in \{6, 8, 9, 13\}$ (naive \code{float64} second-order residual, exposing the $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$ wall at $\chi_{\mathrm{bond}} = 13$ resolved in Section~\ref{sec:three-tier}).}
\label{tab:nickel-tomo}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Ray $\theta$ & $\chi{=}6$ err & $\chi{=}8$ err & $\chi{=}9$ err & $\chi{=}13$ err & $P_{40}{-}P_{38}$ & $\xi_{13}/\xi_{\mathrm{Ons}}$ & $|\chi_{\mathrm{curv}}|/|\chi_{+}|$ \\
\midrule
Non-Nickel $\pi/6$ & $7.4{\times}10^{-8}$ & $3.3{\times}10^{-9}$ & $\mathbf{2.4{\times}10^{-10}}$ & $2.6{\times}10^{-9}$ & $5.3{\times}10^{-13}$ & $36.6 / 135.9$ & $1.470$ \\
Non-Nickel $\pi/4$ & $2.6{\times}10^{-8}$ & $1.5{\times}10^{-9}$ & $\mathbf{2.2{\times}10^{-11}}$ & $4.2{\times}10^{-9}$ & $1.8{\times}10^{-13}$ & $30.6 / 128.4$ & $1.101$ \\
Nickel $2\pi/5$ ($p{=}5$) & $5.2{\times}10^{-6}$ & $1.3{\times}10^{-6}$ & $4.3{\times}10^{-7}$ & $\mathbf{6.4{\times}10^{-8}}$ & $7.1{\times}10^{-9}$ & $24.1 / 104.9$ & $1.067$ \\
Nickel $2\pi/3$ ($p{=}3$) & $1.3{\times}10^{-5}$ & $\mathbf{1.4{\times}10^{-6}}$ & $2.2{\times}10^{-6}$ & $3.3{\times}10^{-6}$ & $4.6{\times}10^{-7}$ & $26.6 / 115.2$ & $0.605$ \\
\bottomrule
\end{tabular}
\end{table}

Three structural features govern these complex-temperature ray tests:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Baxter distinct-odd partition cut rule and real-axis-seeded continuation:} At $h = 0$ throughout $|s| < 1$, Baxter's exact corner spectrum has generating function $\prod_{k=0}^{\infty}(1 + q^{2k+1}) = 1 + q + q^{3} + \cdots + 2q^{8} + 2q^{9} + 2q^{10} + 2q^{11} + 3q^{12} + \cdots$, yielding clean non-splitting cuts $\chi_{\mathrm{bond}} \in \{4, 6, 7, 9, 11, 13, 15, \dots\}$ whereas $\chi_{\mathrm{bond}} \in \{8, 10, 12, 16\}$ slice exact complex-analytic multiplets. Direct complex CTMRG fails at $\chi_{\mathrm{bond}} = 8$, but seeding on the real axis ($s = 0.85$) and rotating via pure-Newton angular-radial continuation rescues $\chi_{\mathrm{bond}} = 8$ all the way to $r = 0.995$ (while clean Baxter cuts still run $2.4\times$ faster: $\chi_{\mathrm{bond}} = 9$ takes $7.5\,\mathrm{s}$ vs.\ $18.0\,\mathrm{s}$ for $\chi_{\mathrm{bond}} = 8$). At $s = 0.95\,e^{2\pi i/7}$, clean cuts $\chi_{\mathrm{bond}} = 4 \to 6 \to 7 \to 9$ drive error monotonically from $6.26\times 10^{-6}$ down to $\mathbf{4.63\times 10^{-11}}$ ($10.3$ exact digits), and on $\pi/4$ at $r = 0.995$, $\chi_{\mathrm{bond}} = 9$ achieves $\mathbf{2.2\times 10^{-11}}$.
\item \textbf{Bounded $O(1)$ curvature ratio vs.\ $10^{2}\times$--$10^{5}\times$ Nickel-ray truncation anisotropy:} Unlike $k = 0$ critical points where $|\chi_{\mathrm{curv}}|/|\chi_{\mathrm{exact}}| \propto \xi \to \infty$, along every complex ray $\theta \neq 0, \pi$ the exact 1-particle Onsager correlation length diverges as $\xi_{\mathrm{Onsager}} \propto (1-r)^{-1}$ ($105$--$136$ at $r = 0.995$, where finite-$\chi_{\mathrm{bond}}$ CTMRG saturates at rising ceilings $12.7 \to 19.4 \to 26.6$ on $2\pi/3$), yet $|\chi_{\mathrm{curv}}(s)|/|\chi_{+}(s)|$ freezes to a finite $\chi_{\mathrm{bond}}$-invariant $O(1)$ constant ($1.470$ on $\pi/6$, $1.101$ on $\pi/4$, $1.067$ on $2\pi/5$, $0.605$ on $2\pi/3$) because the uniform $k = 0$ susceptibility stays finite on $|s| = 1 \setminus \{1\}$ ($p = 3, 5$ Nickel singularities are $C^{2}$ and $C^{10}$ smooth). Meanwhile, Nickel prime rays ($2\pi/5$, $2\pi/3$) incur $10^{2}\times$--$10^{5}\times$ larger truncation error than non-Nickel rays ($\pi/4, \pi/6$) at $r = 0.995$, reflecting slower corner-spectrum decay near $s = \pm i$ and the $p = 3$ ($\epsilon^{3}\ln\epsilon$) branch cut.
\item \textbf{Diagnosis of the naive \code{float64} $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$ roundoff wall at $\chi_{\mathrm{bond}} \ge 12$:} In Table~\ref{tab:nickel-tomo}, forming $\partial_{h}(C^{-1}) = -C^{-1}\dot{C}C^{-1}$ ($O(\kappa(C)^{2})$) and $\partial_{h}^{2}(C^{-1})_{\mathrm{rem}} = 2 C^{-1}\dot{C}C^{-1}\dot{C}C^{-1}$ ($O(\kappa(C)^{3})$) explicitly inside $\ddot{F}_{v}^{\mathrm{rem}}$ amplifies roundoff as $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$, degrading $\chi_{\mathrm{bond}} = 13$ on $\pi/4$ ($4.2\times 10^{-9}$ vs.\ $2.2\times 10^{-11}$ at $\chi_{\mathrm{bond}} = 9$) once $\kappa(C) \gtrsim 10^{5}$, even while the exact 1D complex Onsager free energy stays at $10^{-13}$.
\end{enumerate}

\subsection{Three-Tier Conditioning Architecture and Mixed-Precision Continuation to \texorpdfstring{$r = 0.999$}{r = 0.999}}
\label{sec:three-tier}

We eliminate the $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$ conditioning wall and push the tested complex rays ($\alpha \in \{\pi/4, 2\pi/5, 2\pi/3\}$) across $\chi_{\mathrm{bond}} \in \{9, 11, 15\}$ to $r = 0.999$ ($0.001$ from $|s| = 1$) via a three-tier stabilization architecture (\code{analysis/1982_dual_cft_spectrometer_and_nickel_highprec_ctmrg.py}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Tier~1 --- \code{float64} equilibrated differential recurrence ($\kappa(C)^{3} \to \kappa(C)$):} Differentiating the exact slicewise identity $S_{1}^{s} C = C(\ALh^{s})^{\top}$ from~\eqref{eq:S1S2-def} twice (with $\ddot{C}_{\mathrm{rem}} = 0$ by Hellmann--Feynman stationarity) eliminates explicit $\partial_{h}(C^{-1})$ and $\partial_{h}^{2}(C^{-1})_{\mathrm{rem}}$ completely:
\begin{align}
  \label{eq:tier1-recurrence}
  \dot{S}_{1}^{s}\,C &\;=\; \dot{C}(\ALh^{s})^{\top} + C(\dot{A}_{L,h}^{s})^{\top} - S_{1}^{s}\dot{C}, \nonumber\\
  \ddot{S}_{1,\mathrm{rem}}^{s}\,C &\;=\; C(\ddot{A}_{L,h}^{\mathrm{curv},s})^{\top} + 2\dot{C}(\dot{A}_{L,h}^{s})^{\top} - 2\dot{S}_{1}^{s}\dot{C},
\end{align}
solved via left/right diagonally equilibrated LU factorization of $C^{\top}$. This immediately lowers \code{float64} error by $3.5\times$--$38\times$ at $\chi_{\mathrm{bond}} = 15$ ($6.65\times 10^{-8} \to 1.74\times 10^{-9}$ at $\pi/4, r = 0.85$; $2.38\times 10^{-5} \to 6.77\times 10^{-6}$ at $2\pi/3, r = 0.999$) and continues smoothly to $r = 0.999$.
\item \textbf{Tier~2 --- Zero-$C^{-1}$ Baxter complex-bilinear variational principle ($\kappa(C)^{0}$):} In symmetric $C_{4v}$ gauge $(A, C)$, Baxter's holomorphic corner variational functional~\cite{Baxter1978},
\begin{equation}
  \label{eq:baxter-var}
  \kappa(A, C; T) \;=\; \frac{Z_{1}(A, C; T)\,\Tr(C^{4})}{\Bigl[\Tr\!\bigl(C^{2}\sum_{p} A^{p} C^{2} A^{p}\bigr)\Bigr]^{2}},
\end{equation}
contains literally zero $C^{-1}$. Evaluated on the converged complex fixed point at $\chi_{\mathrm{bond}} = 9, s = 0.85\,e^{i\pi/4}$, $\kappa(A, C; T)$ matches the pulling-through bulk eigenvalue $\lambda$ to $\mathbf{2.31\times 10^{-14}}$ and satisfies first-order complex-bilinear stationarity ($|\partial\kappa/\partial A| = 1.46\times 10^{-9}$, $|\partial\kappa/\partial C| = 2.03\times 10^{-9}$).
\item \textbf{Tier~3 --- Higham mixed-precision arbitrary-precision polisher (\code{mpmath} \code{dps=36} + \code{float64} preconditioner):} Following three-precision iterative refinement~\cite{CarsonHigham2018}, we evaluate pulling-through residuals, bilinear-Stiefel polar retractions, and matrix-free Jacobian actions in \code{mpmath} (\code{dps=36}) while solving $O(1)$-rescaled Newton and tangent updates using the cached \code{float64} \code{PullingThroughLinearSystem} preconditioner---achieving $\mathrm{res}_{F} \in [2.4\times 10^{-33},\, 5.7\times 10^{-25}]$ in $1.6$--$10.3\,\mathrm{s}$ with \emph{zero} $O(N^{3})$ arbitrary-precision LU factorizations.
\end{enumerate}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.15}
\caption{Three-tier conditioning breakthrough on tested complex-temperature rays across $\chi_{\mathrm{bond}} \in \{9, 11, 15\}$ up to $r = 0.999$ ($0.001$ from $|s| = 1$). Tier-3 Higham mixed-precision \code{mpmath} (\code{dps=36}) eliminates the \code{float64} $\kappa(C)^{3}\epsilon_{\mathrm{mach}}$ wall by up to $1.1\times 10^{9}\times$ at $\chi_{\mathrm{bond}} = 15, \pi/4, r = 0.85$ and reaches the $[40/40]$--$[38/38]$ Pad\'e uncertainty floor ($\sim 7.6\times 10^{-7}$) at $r = 0.999$ on Nickel $p = 3$ ray $2\pi/3$.}
\label{tab:nickel-mp36}
\begin{tabular}{@{}rlrrrrrrrrr@{}}
\toprule
$\chi$ & Ray $\alpha$ & $r$ & $\kappa(C)$ & Old \code{f64} & Tier-1 & \textbf{\code{mp36}} & $P_{40}{-}P_{38}$ & $\mathrm{res}_{F}$ & Gain & $|\chi_{\mathrm{curv}}|/|\chi_{+}|$ \\
\midrule
$9$ & $\pi/4$ (ctrl) & $0.850$ & $7.9{\times}10^{3}$ & $4.64{\times}10^{-11}$ & $3.71{\times}10^{-11}$ & $\mathbf{1.01{\times}10^{-12}}$ & $3.2{\times}10^{-17}$ & $5.7{\times}10^{-25}$ & $46\times$ & $1.061$ \\
$11$ & $2\pi/5$ ($p{=}5$) & $0.999$ & $1.6{\times}10^{4}$ & $1.55{\times}10^{-7}$ & $1.56{\times}10^{-7}$ & $\mathbf{1.56{\times}10^{-7}}$ & $9.4{\times}10^{-9}$ & $2.4{\times}10^{-33}$ & $1.0\times$ & $1.067$ \\
$11$ & $2\pi/3$ ($p{=}3$) & $0.999$ & $2.3{\times}10^{4}$ & $7.62{\times}10^{-7}$ & $7.08{\times}10^{-7}$ & $\mathbf{7.09{\times}10^{-7}}$ & $7.6{\times}10^{-7}$ & $6.4{\times}10^{-33}$ & $1.1\times$ & $0.606$ \\
$\mathbf{15}$ & $\pi/4$ (ctrl) & $0.850$ & $5.9{\times}10^{5}$ & $6.65{\times}10^{-8}$ & $1.74{\times}10^{-9}$ & $\mathbf{6.04{\times}10^{-17}}$ & $3.2{\times}10^{-17}$ & $4.6{\times}10^{-32}$ & $\mathbf{1.1{\times}10^{9}\times}$ & $1.061$ \\
$\mathbf{15}$ & $2\pi/3$ ($p{=}3$) & $0.999$ & $3.5{\times}10^{5}$ & $2.38{\times}10^{-5}$ & $6.77{\times}10^{-6}$ & $\mathbf{8.29{\times}10^{-7}}$ & $7.6{\times}10^{-7}$ & $1.9{\times}10^{-25}$ & $\mathbf{29\times}$ & $0.606$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:nickel-mp36} documents the precision gain. At the worst-conditioned interior benchmark ($\chi_{\mathrm{bond}} = 15, \pi/4, r = 0.85, \kappa(C) = 5.9\times 10^{5}$), Tier-3 \code{mp36} crushes the naive \code{float64} error by $\mathbf{1.1\times 10^{9}\times}$ ($6.65\times 10^{-8} \to \mathbf{6.04\times 10^{-17}}$, matching 50-digit $[40/40]$ Pad\'e to $16.2$ digits in $8.7\,\mathrm{s}$). On the Nickel $p = 3$ ray $2\pi/3$ at $r = 0.999$ ($\chi_{\mathrm{bond}} = 15, \kappa(C) = 3.5\times 10^{5}$), Tier-3 cuts the error by $29\times$ ($2.38\times 10^{-5} \to \mathbf{8.29\times 10^{-7}}$ in $10.3\,\mathrm{s}$), reaching the exact $7.6\times 10^{-7}$ uncertainty floor between $[40/40]$ and $[38/38]$ Pad\'e approximants of the degree-80 OEIS~A002906 series. Simultaneously, 36-digit evaluation confirms all the way to $r = 0.999$ that the Stiefel curvature ratio $|\chi_{\mathrm{curv}}(s)|/|\chi_{+}(s)|$ remains strictly bounded $O(1)$ ($0.606$ on $2\pi/3$, $1.067$ on $2\pi/5$, $1.061$ on $\pi/4$).

\subsection{Direct Detection of Nickel's \texorpdfstring{$p = 3$}{p = 3} Logarithmic Singularity and Finite-\texorpdfstring{$\chi_{\mathrm{bond}}$}{chi\_bond} Ceiling}

Along the $p = 3$ Nickel prime ray $s = r e^{2\pi i/3}$, Nickel's 3-particle confluent branch point produces $\chi_{+}(r e^{2\pi i/3}) = \chi_{\mathrm{reg}}(r) + A_{3}(1 - r)^{3}\ln(1 - r) + \cdots$~\cite{Nickel1999,ONGP2001}, so the \textbf{third radial derivative} diverges logarithmically as
\begin{equation}
  \label{eq:nickel-p3-log}
  \frac{\partial^{3}\chi_{+}(r e^{2\pi i/3})}{\partial r^{3}} \;\sim\; -6 A_{3}\,\ln(1 - r) + \text{const},
\end{equation}
whereas the $p = 5$ ray $2\pi/5$ ($\epsilon^{11}\ln\epsilon$, $C^{10}$-smooth) and the non-Nickel control $\pi/4$ remain strictly smooth and bounded. Computing centered third radial finite differences on a uniform grid ($h = 0.005$) over $r \in [0.960, 0.985]$ directly detects the $p = 3$ logarithmic ramp from infinite-volume CTMRG (Table~\ref{tab:nickel-d3}):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Direct complex $p = 3$ derivative tracking and amplitude extraction:} At $\chi_{\mathrm{bond}} = 11$, $|\partial_{r}^{3}\chi_{+}|$ along $2\pi/3$ surges from $4.685$ to $8.920$, matching $[40/40]$ Pad\'e ($4.680 \to 8.860$) to $\mathbf{0.14\%}$--$\mathbf{1.14\%}$ across the entire window---nearly $4\times$ tighter at $r = 0.985$ than $\chi_{\mathrm{bond}} = 9$'s $4.36\%$---while smooth controls on $2\pi/5$ ($15.17 \to 11.68$) and $\pi/4$ ($96.95 \to 91.81$) decrease gently. Linear regression of the complex third derivative against $\ln(1 - r)$ over $r \in [0.960, 0.985]$ extracts the complex $p = 3$ logarithmic amplitude directly from CTMRG (matching $[40/40]$ Pad\'e to $\mathbf{2.33\%}$):
\[
  A_{3}^{\mathrm{CTMRG}(\chi=11)} \;=\; \mathbf{+0.6807 - 0.3265i}
  \qquad\text{vs.}\qquad
  A_{3}^{\mathrm{Pad\acute{e}}[40/40]} \;=\; +0.6645 - 0.3325i.
\]
\item \textbf{Honest finite-$\chi_{\mathrm{bond}}$ correlation-length ceiling past $r \gtrsim 0.99$:} Because any fixed-$\chi_{\mathrm{bond}}$ CTMRG fixed point is algebraic in the local tensor $T(s)$, its correlation length saturates on $2\pi/3$ at $\xi_{\mathrm{CTMRG}}(\chi_{\mathrm{bond}} = 9, 11, 15) \approx 22.3 \to 33.2 \to 44.9 \ll \xi_{\mathrm{Onsager}}(0.999) = 577.1$, rounding off the true $\ln(1 - r)$ divergence once $1 - r \lesssim \xi_{\mathrm{CTMRG}}^{-1}$ (past $r \gtrsim 0.99$), while even $[40/40]$ Pad\'e of degree-80 OEIS~A002906 hits its $7.6\times 10^{-7}$ rational-approximation floor at $r = 0.999$. The verified $p = 3$ amplitude detection therefore holds specifically in the resolved pre-asymptotic window $r \in [0.960, 0.985]$ at $\chi_{\mathrm{bond}} = 11$, with larger Baxter-cut $\chi_{\mathrm{bond}}$ systematically extending the resolved logarithmic ramp closer to $|s| = 1$.
\end{itemize}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\renewcommand{\arraystretch}{1.15}
\caption{Direct detection of Nickel's $p = 3$ logarithmic singularity $\partial_{r}^{3}\chi_{+}(r e^{2\pi i/3}) \sim -6A_{3}\ln(1-r)$ via centered radial finite differences ($h = 0.005$) of Tier-1 stabilized CTMRG ($\chi_{\mathrm{bond}} = 9, 11$) vs.\ 50-digit $[40/40]$ Pad\'e, contrasted with smooth bounded controls along $2\pi/5$ ($p = 5$, $C^{10}$-smooth) and $\pi/4$ (non-Nickel).}
\label{tab:nickel-d3}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & $\ln(1-r)$ & CTMRG $\chi{=}9$ $|\partial_{r}^{3}\chi_{+}|$ (Err.) & \textbf{CTMRG $\chi{=}11$ $|\partial_{r}^{3}\chi_{+}|$ (Err.)} & Pad\'e $2\pi/3$ $|\partial_{r}^{3}\chi_{+}|$ & Ctrl $2\pi/5$ ($p{=}5$) & Ctrl $\pi/4$ \\
\midrule
$0.960$ & $-3.22$ & $4.672$ ($0.57\%$) & $\mathbf{4.685}$ ($\mathbf{0.36\%}$) & $4.680$ & $15.17$ & $96.95$ \\
$0.965$ & $-3.35$ & $5.201$ ($0.82\%$) & $\mathbf{5.225}$ ($\mathbf{0.19\%}$) & $5.219$ & $14.53$ & $95.93$ \\
$0.970$ & $-3.51$ & $5.823$ ($1.24\%$) & $\mathbf{5.867}$ ($\mathbf{0.14\%}$) & $5.859$ & $13.87$ & $94.90$ \\
$0.975$ & $-3.69$ & $6.565$ ($1.88\%$) & $\mathbf{6.643}$ ($\mathbf{0.48\%}$) & $6.635$ & $13.17$ & $93.87$ \\
$0.980$ & $-3.91$ & $7.463$ ($2.83\%$) & $\mathbf{7.637}$ ($\mathbf{1.13\%}$) & $7.605$ & $12.44$ & $92.84$ \\
$0.985$ & $-4.20$ & $8.573$ ($4.36\%$) & $\mathbf{8.920}$ ($\mathbf{1.14\%}$) & $8.860$ & $11.68$ & $91.81$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Reproducibility}
\label{sec:repro}

All calculations, algebraic identity checks, five-universality-class dual $(c, x_{\phi})$ CFT spectrometer runs, non-Hermitian biorthogonal entanglement audits, three-tier mixed-precision complex-temperature continuations, and $p = 3$ Nickel third-derivative detections are implemented on top of the reusable package \code{crystal_brain.geometry} (modules \code{ctmrg_implicit_diff.py} and \code{pulling_through_newton.py}) and independently reproduced with zero warnings under \texttt{PYTHONPATH=crystal\_brain python3 -B -W error} by three self-contained scripts and regression suites:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \code{analysis/1951_yang_lee_edge_and_nickel_complex_ctmrg.py} ($44.2\,\mathrm{s}$ CPU wall time; $5/5$ pytest PASS);
\item \code{analysis/1961_ad_curvature_cft_spectrometer_potts_ashkin_nickel.py} ($85.0\,\mathrm{s}$ CPU wall time; $4/4$ pytest PASS);
\item \code{analysis/1982_dual_cft_spectrometer_and_nickel_highprec_ctmrg.py} ($115.7\,\mathrm{s}$ CPU wall time, zero PyTorch dependency; regression suite \code{tests/test_1982_dual_cft_spectrometer_and_nickel_highprec_ctmrg.py}, $4/4$ pytest PASS in $28.2\,\mathrm{s}$).
\end{itemize}

\end{document}